\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{sky}{RGB}{120,170,215}
\definecolor{sand}{RGB}{226,160,96}
\definecolor{leaf}{RGB}{120,180,140}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Limit laws for finite type invariants of random knots},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pro}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\lk}{\operatorname{lk}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PB}{\mathit{PB}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Limit laws for finite type invariants\\[3pt]
of random knots\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 25 December 2026}
\end{center}

\begin{abstract}
Even-Zohar, Hass, Linial and Nowik conjectured that a knot invariant of finite type and order
$m$, evaluated on the knot of a uniformly random petal diagram with $2n+1$ petals and divided by
$n^m$, converges in distribution. We prove the conjecture, with convergence of all moments. The
same theorem holds for random grid diagrams and for closed polygons whose $n$ vertices are independent
random points with a common law that gives mass zero to every plane. The limit is an explicit iterated
Stratonovich integral with a closed formula for all moments, and it has a density if the order is exactly $m$.
As a consequence, such a polygon, for example with vertices uniform in a cube or on a sphere, is knotted with
probability tending to one. The linking number of two independent polygons of this kind with the same vertex law, divided by
$n$, converges in distribution as well. Its limit is never normal, contrary to a conjecture in the literature.
In all three models the genus and the braid index of the knot tend to infinity in probability. For petal and grid
diagrams the mean genus and the mean unknotting number grow at least linearly, and the mean genus is at most a
constant times $n^{3/2}$. The writhe of a random grid diagram, divided by $n$, has an explicit limit law.
For closures of random braids with $\ell$ letters and for random two-bridge knots with $c$ crossings we prove limit
laws at the scales $\ell^{m/2}$ and $c^{m/2}$, given by iterated integrals of Brownian motion. For petal diagrams and a single
invariant the convergence is also proved in Lean, from three known facts about finite type invariants.
\end{abstract}

\sect{Results}

How large is a knot invariant on a random knot, and what is its law? For invariants of finite
type, also called Vassiliev invariants, Even-Zohar, Hass, Linial and Nowik \cite{ehln} studied
this in the \emph{petal model}. A petal diagram is a plane curve with $2n+1$ straight strands
through one point, joined by $2n+1$ petals. The heights of the strands at that point form a
permutation, and every knot arises in this way \cite{adams}. Taking the permutation uniformly at random gives a
random knot $K_{2n+1}$. They computed the moments of the Casson invariant and of the invariant
of order three, found the limit law of the linking number for the corresponding links, and
conjectured the following \cite[Conjecture~5]{ehln}. \emph{If $v$ has order $m$, then
$v(K_{2n+1})/n^m$ converges weakly to a limit distribution as $n\to\infty$.}

We prove this for three models at once. In each of them the random knot $K_n$ is built from
$n$ pieces $\zeta_1,\dots,\zeta_n$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \emph{Petal model.} The knot of a petal diagram with $2n+1$ petals and a uniform permutation. A piece is the pair
$\zeta_k=(X_k,Y_k)$ of the heights of two consecutive strands.
\item \emph{Grid model.} Take two independent uniform permutations $X$ and $Y$ of $\{1,\dots,n\}$ and the
closed path $(X_1,Y_1)\to(X_2,Y_1)\to(X_2,Y_2)\to(X_3,Y_2)\to\cdots\to(X_1,Y_1)$. Vertical
segments pass over horizontal ones. A piece is a horizontal segment $\zeta_k=(X_k,X_{k+1},Y_k)$.
\item \emph{Polygon model.} The closed polygon in $\R^3$ whose vertices $\xi_1,\dots,\xi_n$ are independent with a
common law $\mu$ that gives mass zero to every plane. A piece is an edge $\zeta_k=(\xi_k,\xi_{k+1})$.
\end{itemize}
Only the order of the heights and coordinates matters. So in the first two models we may take all $X_k,Y_k$ independent and uniform in $[0,1]$.
Consecutive pieces of a grid or a polygon share a vertex, and other pairs of pieces are independent. Let $\nu$ be the law of one piece.

Finite type invariants are real valued here. The weight system $W_v$ of an
invariant $v$ of order at most $m$ is its value on singular knots with $m$ double points. It is a function of chord
diagrams with $m$ chords, and it vanishes exactly when the order of $v$ is less than $m$.

The limits are described by one kernel. A piece $\zeta$ and a further random point $\rho$ give a closed loop $c(\zeta,\rho)$. For polygons $\rho$ has the law $\mu$, and the loop is the triangle
$\xi\to\xi'\to\rho\to\xi$ over the edge $\zeta=(\xi,\xi')$. For grids $\rho$ is uniform in $[0,1]$, and the loop is the boundary of the rectangle with sides $[X,X']$ and $[\rho,Y]$ over the horizontal segment $\zeta=(X,X',Y)$. For petals no point $\rho$
is needed. The two strands and the petal between them form a loop. Let
\begin{equation}\label{Lambda}
   \Lambda(\zeta,\zeta')=\E\,\lk\bigl(c(\zeta,\rho),c(\zeta',\rho')\bigr)
\end{equation}
with independent $\rho,\rho'$. This is a bounded kernel. It is symmetric for polygons and grids and antisymmetric for petals, where the first piece is the one that comes first along the knot. For a
pairing $P$ of $\{1,\dots,2m\}$ let $D_P$ be the chord diagram with $2m$ points on a circle, numbered in order, and chords $P$. Let $J$ be a set of disjoint pairs
$\{i,i+1\}$ in $\{1,\dots,2m\}$. These pairs and the remaining single points divide $\{1,\dots,2m\}$ into $b=2m-|J|$ blocks. Number the blocks in order and let $\langle i\rangle$ be the number of the block that contains $i$. Put
\begin{equation}\label{topkernel}
   \mathcal K_v^J(\zeta_1,\dots,\zeta_b)=\sum_{P\cap J=\emptyset}W_v(D_P)\prod_{(i,j)\in P,\ i<j}\Lambda(\zeta_{\langle i\rangle},\zeta_{\langle j\rangle})
\end{equation}
and let $\overline{\mathcal K}{}_v^J$ be the integral of this function over $\nu$ in the variables of the pairs in $J$. This is a function of the variables of the single points. The pairings that contain a pair of $J$ are left out. Their diagrams have an isolated chord, and $W_v(D_P)=0$ for them.

\begin{theorem}\label{main}
Let $K_n$ be a random knot from one of the three models and let $v$ be a knot invariant of finite type
of order at most $m$, $m\ge1$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item[(a)] As $n\to\infty$, $v(K_n)/n^m$ converges in distribution to a random variable $L_v$, and all
its moments converge to those of $L_v$. For finitely many invariants the convergence is joint.
\item[(b)] Let $\beta$ be Gaussian white noise with intensity $dt\,\nu(d\zeta)$ on $[0,1]\times\{\zeta\}$. Then
\begin{equation}\label{limitformula}
  L_v=\sum_J2^{-|J|}\int_{0<t_1<\dots<t_b<1}\overline{\mathcal K}{}_v^J\;\prod_{s\ \mathrm{single}}\beta(dt_s,d\zeta_s)\prod_{s\ \mathrm{pair}}dt_s ,
\end{equation}
where $s$ runs over the $b=2m-|J|$ blocks of $J$. In particular
\begin{equation}\label{meanformula}
  \lim_{n\to\infty}\frac{\E\,v(K_n)}{n^m}=\frac1{2^m\,m!}\sum_PW_v(D_P)\,\tau(P),\qquad
  \tau(P)=\E\prod_{(i,j)\in P,\,i<j}\Lambda\bigl(\zeta_{\lceil i/2\rceil},\zeta_{\lceil j/2\rceil}\bigr),
\end{equation}
where $\zeta_1,\dots,\zeta_m$ are independent of law $\nu$ and $P$ runs over the pairings that contain none of the pairs $\{2s-1,2s\}$.
\item[(c)] If the order of $v$ is exactly $m$, then $L_v$ is not constant and its law has a density.
\end{enumerate}
\end{theorem}

Part (a) for the petal model is the conjecture. In his survey \cite[Section~5.4]{survey}
Even-Zohar also conjectured, for the petal, grid and polygon models, that an invariant of order $m$ has typical order of magnitude
$n^m$. Theorem~\ref{main} confirms this. The probability that $|v(K_n)|\ge \varepsilon n^m$ tends to
$\Pro(|L_v|\ge\varepsilon)$, which is close to one for small $\varepsilon$.

\paragraph{Random polygons are knotted.}
Frisch and Wasserman \cite{fw} and Delbr\"uck \cite{delbruck} conjectured that a long random closed curve is knotted with probability tending to one. For self-avoiding polygons on the cubic lattice this was proved by Sumners and Whittington \cite{sw} and by Pippenger \cite{pippenger}, for
closed polygons with Gaussian steps, independent up to the condition that the polygon closes, by Diao, Pippenger and Sumners \cite{dps} and by Jungreis \cite{jungreis}, and for polygons with edges of equal length by Diao \cite{diao}. A short part of such a polygon is already knotted with positive probability, and Jungreis also finds knots on a large scale. These arguments do not carry over directly when the vertices, and not the steps, are independent, since then
a typical edge is as long as the whole polygon. Polygons of this kind were introduced by Millett \cite{millett}. With vertices uniform in a cube they serve as a model of confined DNA \cite{arsuaga}. For uniform vertices in a cube, Flapan and Kozai \cite[Theorems~2.4 and~2.6]{fk} studied the straight embedding of the complete graph on $n$ such vertices, namely the expected sum of the squared linking numbers of all pairs of disjoint cycles and of the squared writhes of all cycles. For a polygon with such vertices Manin \cite[Corollary~1.3]{manin} proved that, with high probability, the least area of a Seifert surface lies between two constant multiples of $\sqrt{n\log n}$.

\begin{corollary}\label{atoms}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If $v$ has order exactly $m\ge2$, then $\sup_x\Pro(v(K_n)=x)\to0$.
\item[(b)] Let $K_n$ be a random knot from the petal model, the grid model or any of the polygon models. Then every fixed knot appears with probability tending to zero. In particular $K_n$ is knotted with probability tending to one. For every $\varepsilon>0$ there is a $\delta>0$ such that the crossing number of $K_n$ is at least
$\delta n$ with probability at least $1-\varepsilon$ for all large $n$.
\end{enumerate}
\end{corollary}

For petals the statement about fixed knots is due to Even-Zohar, Hass, Linial and Nowik \cite{petaluma}, who prove the rate $O(n^{-1/10})$, also for the probability that the Casson invariant $v_2$ takes a given value, and for grids to Witte \cite{witte}, with the same rate. For polygons with independent
vertices, for example uniform in a cube or on a sphere, we found no earlier proof. For vertices uniform in a cube the conjecture of Frisch, Wasserman and Delbr\"uck is described as yet to be verified in \cite[Section~1]{petaluma}, and the survey \cite[Section~3.4]{survey} says that it is not known how likely the unknot is in this model. For six points on a sphere the knot is a trefoil with probability exactly $1/(16\pi^2)$ \cite{gps}. For large $n$ we found numerical studies only, such as \cite{arsuaga}. Kolpakov and Rivin \cite{kr} study the image of a Hamiltonian cycle of a regular simplex under a uniformly random orthogonal projection to $\R^3$. They show that it has the same law of knot types as the polygon with independent normal vertices, so the corollary applies to it too. For random orthogonal projections of two fixed disjoint closed curves from a space of higher dimension, Westenberger \cite{west} computed the second moment of their linking number. The survey also conjectures that the mean crossing number grows faster than linearly \cite[Section~5.4]{survey}. A single invariant cannot show this, since for a nontrivial knot $K$ the number $|v(K)|$ is at most a constant times the $m$th power of the crossing number \cite{bn}. Corollary~\ref{generic} in Section~\ref{genus} adds that the genus and the braid index of $K_n$ tend to infinity in probability, and that $K_n$ is not equivalent to its mirror image with probability tending to one. In the petal model Proposition~\ref{bennequin} shows that the genus, the genus in the four-ball and the unknotting number are at least a constant times $n$ with probability bounded below, so their means grow at least linearly. Proposition~\ref{gridwrithe} shows the same in the grid model. For this it gives the limit law of the writhe of a random grid diagram divided by $n$. From simulations Doig \cite{doig} conjectured the variance $n^2/18$ and the kurtosis $3.5$ for this writhe. The variance is $n(4n-5)/72$ for $n\ge4$, and the kurtosis tends to $\frac{87}{25}$. The limit law itself is known from other statistics of random permutations. In the other direction Proposition~\ref{gridgenus} bounds the mean genus in the petal and grid models by a constant times $n^{3/2}$. Computations suggest faster than linear growth and are compatible with this order.

\paragraph{The linking number of two polygons.}
The kernel $\Lambda$ can be read off from links. Let $\lambda_1,\lambda_2,\dots$ be the nonzero eigenvalues of the operator with kernel $\Lambda$ on $L^2(\nu)$, listed with multiplicity, and $\|\Lambda\|^2=\E\Lambda(\zeta,\zeta')^2=\sum_j\lambda_j^2$ for independent $\zeta,\zeta'$.

\begin{proposition}\label{links}
Let $K_n$ and $K'_{n'}$ be independent random polygons with $n$ and $n'$ vertices of law $\mu$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] $\E\,\lk(K_n,K'_{n'})^2=nn'\|\Lambda\|^2$ for all $n,n'\ge3$, and $\|\Lambda\|^2\ge\frac1{90}$ for every $\mu$.
\item[(b)] As $n,n'\to\infty$, $\lk(K_n,K'_{n'})/\sqrt{nn'}$ converges in distribution to $\sum_j\lambda_jg_jg_j'$ with independent standard normal $g_j,g_j'$. The limit has the characteristic function $\prod_j(1+\lambda_j^2u^2)^{-1/2}$.
\item[(c)] $\displaystyle\lim_{n\to\infty}\frac{\E\,v_2(K_n)}{n^2}=\frac18\,\|\Lambda\|^2=\frac18\cdot\frac{\E\,\lk(K_n,K'_n)^2}{n^2}$ for the Casson invariant $v_2$.
\item[(d)] If $\mu$ is invariant under a reflection, then the limit law in \textup{(b)} determines the law of $L_v$ for every finite type invariant $v$.
\end{enumerate}
\end{proposition}

Part (c) compares leading coefficients for long polygons. It says nothing about small $n$. A polygon with three vertices is never knotted, but two triangles can be linked. If $\mu$ is invariant under a reflection, the linking numbers of two long polygons determine by (d) the limit laws of all finite type invariants of one polygon. This uses the whole limit law in (b) and not only its variance. For the cube the formula in (a) is due to Arsuaga et al.\ \cite{abdks} for $n=n'$ and to Flapan and Kozai \cite[Lemma~2.3]{fk} in general. Part (b) implies that the mean of $|\lk(K_n,K_n')|$ is asymptotic to a constant times $n$. This linear growth was seen numerically in \cite{pml}, where it was taken as a sign that the linking number follows a normal law. The survey \cite[Section~3.4]{survey} records the conjecture, with reference to \cite{pml} and to a thesis of Karadayi \cite{karadayi}, that $\lk(K_n,K'_{n'})/\sqrt{nn'}$ converges to a normal law. It doubts this and expects tails that decay exponentially. Simon \cite{simon} expects a mixture of centred normal laws. Part (b) settles the question for every $\mu$. Given all $g_j'$ the limit is a centred normal variable, so it is such a mixture. It is not normal, since its fourth cumulant $6\sum_j\lambda_j^4$ is positive, and its kurtosis is $3+6\sum_j\lambda_j^4/\|\Lambda\|^4$. Its moment generating function $\prod_j(1-\lambda_j^2s^2)^{-1/2}$ is finite exactly for $|s|<1/\max_j|\lambda_j|$, so the tails do decay exponentially.

By (a) with $n=n'=3$,
$9\|\Lambda\|^2$ is the probability that two random triangles are linked. The bound in (a) comes from the theorem of Conway and Gordon \cite{cg} on six points in space. By (c) the mean of $v_2(K_n)$ is at least $(\frac1{720}+o(1))\,n^2$ for every $\mu$. In the cube two random triangles are linked with probability about $0.1524$. Flapan and Kozai \cite[Appendix~A]{fk} found $152{,}402{,}780$ linked pairs among $10^9$ samples, and our own sample agrees (Section~\ref{checks}). So the mean of $v_2$ is asymptotic to about $0.00212\,n^2$. For uniform vertices in a cube Smith and Panagiotou \cite[Theorem~3.2]{sp} proved that the mean of $v_2(K_n)$ is a quadratic polynomial in $n$ with a positive leading coefficient, and they estimated this coefficient by simulation as $0.0021$. Part (c) identifies it as $\frac18\|\Lambda\|^2$ for every $\mu$.

The second-moment identity in (a) and the leading mean in (c) also follow from earlier results on spatial complete graphs. Put $p=9\|\Lambda\|^2$. On $n\ge6$ independent vertices the expected number of linked unordered pairs of disjoint triangles is $10\binom n6p$. In a straight embedding each such pair contributes one to the sum of squared linking numbers. Take expectations in Morishita and Nikkuni \cite[Theorem~1.6]{mnk} and divide by $(n-1)!/2$, the number of unoriented Hamiltonian cycles. Exchangeability gives the exact formula
\[
    \E\,v_2(K_n)=(n-5)\left(\frac{np}{72}-\frac1{120}\right).
\]
The corresponding lower bound $(n-5)(n-6)/720$ is \cite[Corollary~1.7]{mnk} after averaging. Similarly apply \cite[Theorem~1.5]{mnl} on $N=n+n'$ vertices. The triangle sum has multiplier ${(2-\mathbf1_{n=n'})(N-6)!}$. Dividing by $(2-\mathbf1_{n=n'})N!/(8nn')$, the number of unordered complementary cycle pairs of lengths $n,n'$, gives $nn'p/9$. Our argument below treats the same quantities through the kernel that determines the limiting distributions.

\paragraph{Moments.}
The sum \eqref{limitformula} is the iterated Stratonovich integral of the kernel $\mathcal K_v^{\emptyset}$ in the sense of Hu and Meyer \cite{hm}. A product of invariants of finite type is again of
finite type, and $L_{vw}=L_vL_w$. So \eqref{meanformula}, applied to products, gives all joint moments of the limits. If $v^k$ has the
weight system $W_{v^k}$, then
\begin{equation}\label{moments}
  \E L_v^k=\frac1{2^{km}\,(km)!}\sum_PW_{v^k}(D_P)\,\tau(P),
\end{equation}
where $P$ runs over the pairings of $\{1,\dots,2km\}$ that contain none of the pairs $\{2s-1,2s\}$. The number $\tau(P)$ is, up to sign, a product of traces of powers $\Lambda^r$, $r\ge2$, of the operator with kernel $\Lambda$. In
the petal and grid models this operator is diagonal in a Fourier basis, and all moments of all $L_v$ are rational if $v$ is rational (Proposition~\ref{spectrum}). For petals the mean of $v(K_{2n+1})$ is a polynomial in $n$ of degree at most $m$ (Proposition~\ref{polynomial}). For the invariants $v_2$ and $v_3$ of
order two and three, normalized as in \cite{ehln}, the formula gives
\begin{center}
\small
\begin{tabular}{lccccc}
 & $\E L_{v_2}$ & $\E L_{v_2}^2$ & $\E L_{v_2}^3$ & $\E L_{v_3}$ & $\E L_{v_3}^2$\\[2pt]\hline\rule{0pt}{12pt}%
petal model & $\frac1{24}$ & $\frac7{960}$ & $\frac{5119}{2419200}$ & $0$ & $\frac{4649}{2721600}$\\[4pt]
grid model & $\frac1{288}$ & $\frac{299}{6220800}$ & $\frac{331687}{438939648000}$ & $0$ & $\frac{22441}{41150592000}$
\end{tabular}
\end{center}
The first row was computed in \cite{ehln} by a different method. The survey \cite[Section~4.2]{survey} prints the second moment $\frac7{960}$ as the variance. The variance of $L_{v_2}$ in the petal model is $\frac7{960}-\frac1{576}=\frac1{180}$. For the grid model the mean $\frac1{288}$ and the variance $\frac7{194400}$ of $L_{v_2}$ are quoted in
\cite[Section~3.6]{survey} from unpublished work of Lavi, Nowik and Even-Zohar. Both agree with the table. For the coefficient $a_4$ of the Conway polynomial in the petal model the exact mean is $n(n-1)(n-2)(7n+11)/5760$ (Section~\ref{models}).

\paragraph{Braids.}
In a braid one crossing change needs one letter rather than two pieces of the curve, and the scale
drops from $n^m$ to $\ell^{m/2}$. Let $w_\ell$ be a product of $\ell$ independent letters, uniform
in $\{\sigma_1^{\pm1},\dots,\sigma_{N-1}^{\pm1}\}$, and let $\widehat w_\ell$ be its closure. It can
only be a knot if $\ell\equiv N-1$ modulo $2$.

\begin{theorem}\label{braids}
Let $N\ge2$, let $v$ be a knot invariant of finite type of order at most $m$, and condition on $\widehat w_\ell$
being a knot. As $\ell\to\infty$ with $\ell\equiv N-1$ modulo $2$, $v(\widehat w_\ell)/\ell^{m/2}$ converges
in distribution, with all moments, to
\begin{equation}\label{braidlimit}
  \sum_{\alpha_1,\dots,\alpha_m}W_v(D_{\alpha_1\cdots\alpha_m})\int_{0<t_1<\dots<t_m<1}
  \circ\,dB_{\alpha_1}(t_1)\cdots\circ dB_{\alpha_m}(t_m).
\end{equation}
Here $\alpha_1,\dots,\alpha_m$ run over the pairs $i<j$ in $\{1,\dots,N\}$, the $B_{ij}$ are independent
Brownian motions with variance $1/(2N(N-1))$ at time $1$, the integrals are Stratonovich
integrals, and $D_{\alpha_1\cdots\alpha_m}$ is the chord diagram on the circle made of $N$ consecutive arcs
in which the $r$th chord joins height $r$ on the two arcs in $\alpha_r$.
\end{theorem}

Let $a_{2k}$ be the coefficient of $z^{2k}$ in the Conway polynomial. The Casson invariant is $v_2=a_2$. For $m=2$ the
limit is a quadratic functional of Brownian motion, and its characteristic function is a
determinant (Proposition~\ref{lawN}). Its mean is $1/8$ for every $N$. For $N=3$ the mean was found by
Ville \cite{ville}. The law for $N=3$ is that of a sum of two independent variables,
$\frac1{12}G^2+Y$, where $G$ is standard normal and $Y$ has density
$6\,e^{4\pi x/\sqrt3}/\cosh(4\sqrt3\,\pi x)$.

\paragraph{Two-bridge knots.}
Every two-bridge knot has a continued fraction with even entries and even length. We write
$K[b_1,\dots,b_{2g}]$ for the closure, by a fixed completion described in Section~\ref{twobridge}, of the braid
$\sigma_1^{2b_1}\sigma_2^{2b_2}\sigma_1^{2b_3}\cdots\sigma_2^{2b_{2g}}$ with nonzero integers $b_i$.
Let $\gamma_b$ be the path in the plane from the origin with successive steps
$b_1e_1,\ b_2e_2,\ b_3e_1,\ b_4e_2,\dots$ along the coordinate axes. The \emph{iterated
integrals} of $\gamma$ are the numbers $\int_{t_1<\dots<t_r}d\gamma_{i_1}(t_1)\cdots d\gamma_{i_r}(t_r)$
with $r\ge0$ and $i_1,\dots,i_r\in\{1,2\}$. For $r=0$ the number is $1$.

\begin{theorem}\label{two}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] For every knot invariant $v$ of finite type of order at most $m$ there is a fixed real linear combination of iterated
integrals of length at most $m$ whose value on $\gamma_b$ is $v(K[b])$ for all $b$. Its coefficients are rational if the values of $v$ are. In particular
$v_2(K[b])=\int x\,dy$ along $\gamma_b$, and $a_{2k}(K[b])$ is the iterated integral of
$dx\,dy\,dx\,dy\cdots dx\,dy$ with $2k$ factors.
\item[(b)] Let $K_c$ be uniform among the two-bridge knots with crossing number $c$, where
mirror images count separately. As $c\to\infty$, $v(K_c)/c^{m/2}$ converges in distribution, with all
moments, to the part of length $m$ of the combination in (a), evaluated with Stratonovich integrals along a planar
Brownian motion on $[0,1]$ whose covariance at time $1$ is $\frac13\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$.
\item[(c)] $v_2(K_c)/c$ converges in distribution to $X$ with
\begin{equation}\label{casson}
\E e^{iuX}=\Bigl(\cosh\tfrac{u}{\sqrt3}-\tfrac{i}{\sqrt3}\sinh\tfrac{u}{\sqrt3}\Bigr)^{-1/2}
=\Bigl(\frac{\cos\frac\pi6}{\cos(\frac\pi6+\frac{iu}{\sqrt3})}\Bigr)^{1/2}.
\end{equation}
The mean of $X$ is $\frac16$, its variance is $\frac29$ and its skewness is $\sqrt2$. Its density is
\[
 f(x)=\frac{3^{3/4}}{4\pi^{3/2}}\;e^{\pi x/(2\sqrt3)}\;\Bigl|\Gamma\Bigl(\tfrac14+\tfrac{i\sqrt3}{2}x\Bigr)\Bigr|^2 ,
\]
so $f(x)/f(-x)=e^{\pi x/\sqrt3}$, and $\Pro(X>0)=0.6307\ldots$
\item[(d)] $\E\,a_{2k}(K_c)/c^k\to\dfrac1{6^k\,k!}$ for every $k\ge0$.
\end{enumerate}
\end{theorem}

Cohen and Ville \cite{cv} showed that the mean of $v_2$ over the two-bridge knots with $c$ crossings approaches
$\frac c6+\frac1{36}-\frac94(-1)^c$. This agrees with (c) and with (d) for $k=1$. They count a knot and its mirror image once. The asymptotics are the same, since $v_2$ takes the same value on both and the fraction of knots that are equivalent to their mirror images is $O(2^{-c/2})$. Baker et
al.\ \cite{baker} proved a central limit theorem for the signature of two-bridge knots and suggested that the approach of Dunfield and Tiozzo \cite{dt} may lead to a more unified set of central limit theorems for knot invariants. Theorem~\ref{two} gives limit theorems for all invariants of finite type. The limit in (c) is not normal. The signature is not of finite type.
Local limit laws for the signature and the linking number of two-bridge links are in the companion paper
\cite{companion}.

\paragraph{Related work.}
The conjecture is stated again in the survey \cite{survey} and in a paper of 2025 by Barthel and Kotorii \cite{bk}, who prove convergence in law for the linking number of random grid
diagrams of links. In \cite{ehln} the moments of $v_2$ and $v_3$ in the petal model are shown to be polynomials in $n$. The writhe of a random diagram is not an invariant of the knot, but it is a sum of the same kind. For petal diagrams its limit law was found by Even-Zohar \cite{ezw}, and Janson \cite{jcyc} proves limit theorems for cyclic and alternating $U$-statistics of order two that are inspired by this case. For grid diagrams Doig \cite{doig} found numerically a variance near $n^2/18$ and a kurtosis near $3.5$, and Proposition~\ref{gridwrithe} gives the limit law, which is known from other statistics of random permutations. Convergence of ordered sums $\sum_{i_1<\dots<i_r}f(X_{i_1},\dots,X_{i_r})$ over independent variables to iterated stochastic integrals is classical, see Janson
\cite[Chapter~11]{janson}. We need a version for neighbouring variables that share a vertex. For braids the invariants are functions on a nilpotent group, where central limit theorems go back to Cr\'epel and Raugi \cite{cr} and, for Markov
chains, to Raugi \cite{raugi}; see also \cite{bb}. Dunfield and Tiozzo \cite{dt} proved a central
limit theorem for the signature of random positive $3$-braids. The iterated integrals in \eqref{braidlimit} are those of the Kontsevich
integral of a braid \cite{kohno}, with Brownian motion in place of the logarithmic forms. Kuznetsov \cite{kuznetsov} wrote the finite type invariants of a braid whose strands are continuous semimartingales as iterated Stratonovich integrals. For long orbits of an ergodic volume-preserving flow, Baader and March\'e \cite{bm} proved that, for almost every starting point, an invariant of order $m$ divided by the $2m$th power of the length converges to a constant multiple of the $m$th power of the asymptotic linking number. Here the linking numbers of independent pieces have mean zero and the limit is random. Coles \cite{coles} treats averages over the periodic orbits of an Axiom A flow. We found no earlier proof of the
conjecture and no earlier limit law for an invariant of order at least two in any of these models. The searches from
22 to 25 December 2026 were limited to the web and arXiv.

\paragraph{Plan.}
Section~\ref{reversal} cuts a knot into loops. Section~\ref{models} describes the loops of the three models. Section~\ref{sums} is a limit
theorem for ordered sums. Section~\ref{proof} proves Theorem~\ref{main}, Corollary~\ref{atoms} and Proposition~\ref{links} and computes the kernels of the petal and grid models. Sections~\ref{braidsec}
and~\ref{twobridge} treat braids and two-bridge knots. Section~\ref{genus} is about genus, braid index, mirror images and the unknotting number, with lower and upper bounds for the genus and the limit law of the writhe of a random grid diagram. Section~\ref{checks} records checks and provenance.

\sect{Loops}\label{reversal}

Let $K_0$ be an oriented closed curve and let $c_1,\dots,c_N$ be closed loops attached to it at distinct points, in this order, all disjoint
otherwise. For $T\subset\{1,\dots,N\}$ let $K_T$ be the closed curve that runs along $K_0$ and traverses the loops with index in $T$. Here each loop is cut open at its attaching point and its two ends are joined to $K_0$ at two neighbouring points, so that $K_T$ is an embedded curve. Let $v$ be a knot invariant and put
\begin{equation}\label{phi}
 \Phi(c_S)=\sum_{T\subset S}(-1)^{|S\setminus T|}\,v(K_T),\qquad\text{so that}\qquad v(K_{\{1,\dots,N\}})=\sum_{S\subset\{1,\dots,N\}}\Phi(c_S).
\end{equation}

\begin{lemma}\label{loops}
Let $v$ have order at
most $m$. If $|S|>2m$, then $\Phi(c_S)=0$. If $|S|=2m$, then
\begin{equation}\label{closed}
 \Phi(c_S)=\sum_PW_v(D_P)\prod_{(i,j)\in P}\lk(c_i,c_j),
\end{equation}
where
$P$ runs over the pairings of $S$.
\end{lemma}
\begin{proof}
We prove more generally the following for a singular curve with $m-a$ double points, whose chord diagram is $D$, and $s$ loops that carry no
double point. We call these loops free and take the alternating sum over the subsets of the free loops. The sum is zero if $s>2a$. If $s=2a$, it is
$\sum_PW_v(D\cup P)\prod_P\lk(c_i,c_j)$ over the pairings $P$ of the free loops. If $a<0$, all terms are
zero. If $a=0$, all terms are equal to $W_v(D)$, and the alternating sum is $W_v(D)$ for $s=0$ and zero for $s>0$. Let
$a\ge1$ and $s\ge2a$. Shrink the first free loop $c_1$ to its base point by a generic homotopy. At the end it contributes nothing and
the alternating sum is zero. During the homotopy $c_1$ passes finitely many times through the rest of the curve or through itself. At such a passage the alternating sum
decreases by a sign $\varepsilon$ times the alternating sum for the curve with one more double point. If the passage
involves another free loop $c_j$, only the sets $T$ that contain $1$ and $j$ contribute, and $s-2\ge2(a-1)$ free loops
remain. Otherwise $s-1>2(a-1)$ free loops remain and the change is zero by induction. For $s>2a$
all changes are zero. For $s=2a$ the passages through $c_j$ add up to
\[
 \Bigl(\sum\varepsilon\Bigr)\sum_{P'}W_v\bigl(D\cup\{(1,j)\}\cup P'\bigr)\prod_{P'}\lk ,
\]
where $P'$ runs over the pairings of the other free loops. The linking number of $c_1$ and $c_j$ decreases by $\varepsilon$ at each such passage and is zero at the end,
so $\sum\varepsilon=\lk(c_1,c_j)$. The linking numbers of the other pairs do not change. Summing over $j$ proves the claim.
\end{proof}

In our models $K_0$ is a fixed trivial curve, and $K_T$ depends up to isotopy only on the loops with index in $T$ and on their order. We therefore regard $\Phi$ as a function on finite sequences of loops, zero on
sequences longer than $2m$, and extend it to a linear functional on the tensor algebra of the real vector
space spanned by loops. Then \eqref{phi} reads
\begin{equation}\label{product}
 v(K_{\{1,\dots,N\}})=\Phi\bigl((1+c_1)\otimes(1+c_2)\otimes\cdots\otimes(1+c_N)\bigr).
\end{equation}
We also allow averages of loops over a probability space, with $\Phi$ evaluated by integration.

\begin{lemma}\label{reverse}
Let $c$ and $\rev c$ be loops such that $c$ followed by $\rev c$ can be inserted at a place of a sequence of loops, and of all its subsequences, without changing the knot. Let $x$ and $y$ be the products of the loops before and after this place. Then
\[
 \Phi(x\otimes c\otimes y)+\Phi(x\otimes\rev c\otimes y)=-\Phi(x\otimes c\otimes\rev c\otimes y).
\]
\end{lemma}
\begin{proof}
The sum of the three terms $\Phi(x\otimes(c+\rev c+c\otimes\rev c)\otimes y)$ is, by \eqref{phi}, the alternating sum over the subsequences of the loops in $x$ and $y$ of the difference of $v$ with and without $c,\rev c$. All these differences are zero.
\end{proof}

\sect{The three models}\label{models}

In each model there are independent random variables $\xi_1,\dots,\xi_n$ with a common law and, independent of them, independent marks $\eta_1,\dots,\eta_n$ with a common law. We put $\xi_{n+1}=\xi_1$ and
$\zeta_k=(\xi_k,\xi_{k+1},\eta_k)$. There is an involution $\eta\mapsto\rev\eta$ that preserves the law of the marks. For $\zeta=(\xi,\xi',\eta)$ let $\rev\zeta=(\xi',\xi,\rev\eta)$. So $\zeta$ and $\rev\zeta$ have the same law $\nu$ if $\xi,\xi',\eta$ are independent. We attach to each $\zeta$ a loop $c(\zeta)$ such that
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(i)] $K_n$ is the curve $K_0$ with the loops $c(\zeta_1),\dots,c(\zeta_n)$,
\item[(ii)] a loop $c(\zeta)$ followed by $c(\rev\zeta)$ can be inserted at any place without changing the knot.
\end{enumerate}
The number of segments of a loop is bounded, so $\Phi$ takes finitely many values on sequences of at most $2m$ loops and is bounded.

\paragraph{Petals.}
Number the strands $0,1,\dots,2n$ in the order of travel. Give them independent uniform heights in $[0,1]$. Their
order is a uniform permutation. If the top strand is moved to the bottom, the knot does not change, since in both positions
the strand can be moved over or under the others to an arc outside all petals. So we may
subtract the height of strand $0$ modulo $1$ from all heights. Strand $0$ is then lowest and the other heights are still independent and
uniform. Move strand $0$ to the outside. The two ends of the path formed by strand $2k-1$, the petal after it and strand $2k$ are then neighbours on the circle that contains the ends of all strands. So this path is a loop $c(\zeta_k)$ attached to the outer curve $K_0$, and the loops for $k=1,\dots,n$ are attached in this order (Figure~\ref{bands}). There are no points $\xi_k$ in this model, and
$\zeta_k=\eta_k=(X_k,Y_k)$ is the pair of heights of the strands $2k-1$ and $2k$. If some loops are removed, the others form the petal diagram given by their heights.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,line cap=round,line width=1.1pt]
 \newcommand{\strand}[2]{\pgfmathsetmacro{\a}{180+#1*180*8/7}\draw[#2] (\a:1.55)--(\a+180:1.55);}
 \newcommand{\petal}[2]{\pgfmathsetmacro{\e}{180+#1*180*8/7+180}\pgfmathsetmacro{\f}{180+(#1+1)*180*8/7}
   \draw[#2] (\e:1.55) .. controls (\e:2.25) and (\f:2.25) .. (\f:1.55);}
 \begin{scope}
 \strand{0}{gray!70}
 \foreach \i/\c in {1/sky,2/sky,3/sand,4/sand,5/leaf,6/leaf}{\strand{\i}{\c}}
 \foreach \i/\c in {0/gray!70,1/sky,2/gray!70,3/sand,4/gray!70,5/leaf,6/gray!70}{\petal{\i}{\c}}
 \node at (0,-2.95) {\small petal diagram, $n=3$};
 \end{scope}
 \begin{scope}[xshift=7.4cm]
 \foreach \i/\c in {1/sky,2/sky,3/sand,4/sand,5/leaf,6/leaf}{\strand{\i}{\c}}
 \foreach \i/\c in {1/sky,2/gray!70,3/sand,4/gray!70,5/leaf}{\petal{\i}{\c}}
 \draw[gray!70] (154.3:1.55) .. controls (154.3:2.3) and (168:2.45) .. (180:2.45)
   arc (180:360:2.45) .. controls (12:2.45) and (25.7:2.3) .. (25.7:1.55);
 \node at (0,-2.95) {\small three loops on the grey curve $K_0$};
 \end{scope}
\end{tikzpicture}
\caption{A petal diagram before and after strand $0$ is moved to the outside. Strands $2k-1$ and $2k$ and the petal between them form the $k$th loop. The crossings are not shown.}
\label{bands}
\end{figure}

Two consecutive strands whose heights are neighbours can be removed together with the petal between them \cite[Corollary~5]{colton}. Let $\rev{(X,Y)}=(Y,X)$. If two strands in a product of loops have the same height, we always regard the later one as slightly higher. So the strands of $c(\zeta)$ followed by $c(\rev\zeta)$ have the heights $X,Y,Y^+,X^+$. The middle two can be removed and then the outer two. This is (ii). The same convention gives the meaning of $c(\zeta)\otimes c(\rev\zeta)$ in \eqref{kappa} below.

\paragraph{Polygons.}
Here $\zeta=(\xi,\xi')$, and there are no marks. Fix once and for all a point $o$ and two linearly independent vectors $\mathbf u$ and $\mathbf w$. Let $L$ be the line through $o$ with direction $\mathbf u$. For small $\varepsilon,\delta>0$ and numbers
\[
 0<t_1<t_1'<t_2<t_2'<\dots<t_N<t_N'<1,\qquad 0<s_1<\dots<s_N<1
\]
the product of the loops $c(\zeta_1),\dots,c(\zeta_N)$, $\zeta_k=(x_k,y_k)$, is the closed curve that visits for $k=1,\dots,N$ the points
\[
 o+\varepsilon t_k\mathbf u,\quad x_k+\delta s_k\mathbf w,\quad y_k+\delta s_k\mathbf w,\quad o+\varepsilon t_k'\mathbf u
\]
and returns at the end through $o+\frac\varepsilon2\mathbf u+\varepsilon^2\mathbf w$ to its first point. So the loops start and end on a short segment $I$ of $L$, in their order in the direction of $\mathbf u$, and the curve returns next to $I$ on the side of $\mathbf w$. The curve $K_0$ without loops runs along $I$ and back.

The knot type depends only on the sequence of loops, as long as $\mathbf u$ and $\mathbf w$ are kept fixed. To see this, let $V$ be a finite set of independent points of law $\mu$ that contains all $x_k,y_k$. Since $\mu$ gives mass zero to every plane, the following holds almost surely. No four points of $V\cup\{o\}$ lie in a plane. A plane that contains $L$ contains at most one point of $V$, and the plane through $o$ spanned by $\mathbf u$ and $\mathbf w$ contains none. For $x\in V$ and two other points $p,q$ of $V\cup\{o\}$ the vector $\mathbf w$ is not in the span of $p-x$ and $q-x$. So for small $\varepsilon$ and $\delta$ two edges of the curve can come close to each other only near $I$, near a point of $V$, or along their whole length if they join the same points. Edges that start at different points of $I$ leave $L$ in different half planes, or they lead to copies of the same point $x$. In the second case they are disjoint because $\mathbf u$, $\mathbf w$ and $x-o$ are linearly independent. The returning part lies in none of these half planes. The copies of an edge between two points of $V$ are translates of each other by multiples of $\mathbf w$. Near $x\in V$ the visits to $x$ are also translates of each other by different multiples of $\mathbf w$, up to a small change of the directions that lead to $I$, and they are disjoint by the condition on $\mathbf w$. Hence the curve has no double points for all small $\varepsilon,\delta$ and all admissible $t_k,t_k',s_k$. These parameters form a connected set, so the knot type is constant. If some loops are removed, the others keep their parameters. So for polygons $\Phi$ is defined for almost all choices of the points in $V$, also if some loops have end points in common, and \eqref{meanloop} below holds for almost all $x$ and $y$. This is all that we use. The directions do matter. For a product of two loops that does not come from a closed polygon, the knot can change if $\mathbf u$ is replaced by $-\mathbf u$.

For (i) let $\zeta_k=(\xi_k,\xi_{k+1})$. For each $k<n$ the curve contains the path from a copy of $\xi_{k+1}$ to $o+\varepsilon t_k'\mathbf u$, along $I$ to $o+\varepsilon t_{k+1}\mathbf u$ and back to the next copy of $\xi_{k+1}$. Up to terms of order $\delta$ it bounds a thin triangle in the plane through $L$ and $\xi_{k+1}$. Every other edge that starts on $I$ starts outside of the path and leaves this plane at once, the returning part meets the plane outside of the triangle, and the edges that do not start on $I$ stay away from the triangle, except for the two edges that continue the path. These meet it only at its corners, because $\mathbf w$ is not in the span of $z-\xi_{k+1}$ and $o-\xi_{k+1}$ for their other end points $z$. So the path can be withdrawn to $\xi_{k+1}$. After this has been done for $k=1,\dots,n-1$, the path through $K_0$ from $\xi_1$ to $\xi_1$ can be withdrawn too, and the polygon $\xi_1\cdots\xi_n$ is left. For (ii) let $c(\xi,\xi')$ and $c(\xi',\xi)$ be neighbours in a product. The path from $\xi'$ to $I$ and back to $\xi'$ between them can be withdrawn as before. This is also true if other loops visit $\xi'$, since their copies of $\xi'$ and their end points on $I$ do not lie between those of the two loops. An edge from another copy of $\xi'$ to a third point $z$ misses the thin triangle, because $\mathbf w$ is not in the span of $z-\xi'$ and $o-\xi'$. Then the two copies of the edge between $\xi$ and $\xi'$ are parallel neighbours and can be withdrawn to $\xi$, and the path from $I$ to $\xi$ and back to $I$ can be withdrawn to $I$.

\paragraph{Grids.}
Here $\xi_k=X_k$, $\eta_k=Y_k$ and $\rev\eta=\eta$. We draw the grid in the strip $0<y<1$, with all horizontal segments below all vertical ones in space, and choose for $K_0$ a curve on the left that contains a short piece $I$ of the line $x=-1$ near the point $(-1,0)$. The loop $c(x,x',y)$ starts on $I$ and passes through the points
\[
 (x,0),\quad(x,y),\quad(x',y),\quad(x',0)
\]
before it returns to $I$. It is the boundary of a rectangle, joined to $I$ by two parallel segments. In a product of loops, segments that would lie on the same line are displaced a little in the order in which the curve runs through them, the horizontal ones upwards and the vertical ones to the right. All segments are parallel to the axes, so the size of the displacements does not matter. For $k<n$ the path between the $k$th and the $(k+1)$st horizontal segment runs from $(X_{k+1},Y_k)$ down to the line $y=0$, to $I$, back to $(X_{k+1},0)$ and up to $(X_{k+1},Y_{k+1})$. The two horizontal parts of this path are parallel neighbours below all vertical segments, so they can be withdrawn. Then the two vertical parts are neighbours above all horizontal segments, and what is left is the vertical segment from $(X_{k+1},Y_k)$ to $(X_{k+1},Y_{k+1})$. After this has been done for $k=1,\dots,n-1$, two horizontal parts on the line $y=0$ remain. They are joined on the left by $K_0$, they are neighbours, and they can be withdrawn together with $K_0$ as for polygons. This leaves the vertical segment from $(X_1,Y_n)$ to $(X_1,Y_1)$. This gives (i). The loop $c(x',x,y)$ is the reverse of $c(x,x',y)$, and (ii) follows in the same way.

\paragraph{Centred loops.}
Let $\zeta$ have the law $\nu$ and let
\begin{equation}\label{kappa}
 \kappa=\E\,c(\zeta),\qquad d=-\tfrac12\,\E\bigl[c(\zeta)\otimes c(\rev\zeta)\bigr],\qquad a(\zeta)=c(\zeta)-\kappa .
\end{equation}
Since $\zeta$ and $\rev\zeta$ have the same law, Lemma~\ref{reverse} gives
\begin{equation}\label{meanloop}
 \Phi(x\otimes\kappa\otimes y)=\Phi(x\otimes d\otimes y)
\end{equation}
for all products $x,y$ of loops, and for polygons for almost all of them. The left side has one loop less than the right side. This is the main point of the proof. The mean of a single loop counts as two loops, and it is zero if $x$ and $y$ together have more than $2m-2$ loops. By \eqref{product} and \eqref{meanloop}, applied at one place after the other,
\begin{equation}\label{factors}
 v(K_n)=\Phi(F_1\otimes\cdots\otimes F_n),\qquad F_k=1+a(\zeta_k)+d .
\end{equation}
Moreover $\E\,\Phi(x\otimes a(\zeta)\otimes y)=0$ if $x$ and $y$ do not depend on $\zeta$.

For petals the loops are independent, and the means follow at once.

\begin{proposition}\label{polynomial}
Let $v$ be a finite type invariant of order at most $m$. In the petal model
\[
 \E\,v(K_{2n+1})=\sum_{s=0}^{m}\binom ns\,\Phi(\kappa^{\otimes s})
\]
is a polynomial in $n$ of degree at most $m$. The same holds for $\E\,v(K_{2n+1})^k$ with $km$ in place of $m$.
\end{proposition}
\begin{proof}
By \eqref{product} and independence the mean is $\Phi((1+\kappa)^{\otimes n})$. By \eqref{meanloop} $\Phi(\kappa^{\otimes s})=\Phi(d^{\otimes s})$, which is zero for $2s>2m$. The power $v^k$ has order at most $km$.
\end{proof}

For the coefficient $a_4$ of the Conway polynomial the degree is at most four. The mean is zero for $n=0$ and $n=1$, and complete enumeration gives $0$, $\frac1{30}$ and $\frac{13}{80}$ for $n=2,3,4$. This determines the polynomial $n(n-1)(n-2)(7n+11)/5760$.

\sect{Ordered sums}\label{sums}

Let $\xi_1,\xi_2,\dots$ and $\eta_1,\eta_2,\dots$ be independent, the $\xi_k$ with a common law and the $\eta_k$ with a common law, on standard Borel spaces. A \emph{block} of length $j\ge1$ at $k$ is
the vector $(\xi_k,\dots,\xi_{k+j};\eta_k,\dots,\eta_{k+j-1})$. A block of length one is a piece $\zeta_k=(\xi_k,\xi_{k+1},\eta_k)$. Fix $r\ge0$, lengths $j_1,\dots,j_r$ and a bounded measurable function
$\Psi$ of $r$ blocks of these lengths. Let
\[
 T_n(\Psi)=\sum\Psi(\text{blocks of lengths }j_1,\dots,j_r\text{ at }k_1,\dots,k_r),
\]
where the sum is over the positions $1\le k_1<\dots<k_r$ with $k_i+j_i<k_{i+1}$ and $k_r+j_r\le n$. The blocks in one
term are then independent. Let $A\subset\{1,\dots,r\}$ be a set of \emph{centred} places. This means that
for $i\in A$ the mean of $\Psi$ over the $i$th block, with the others fixed, is zero. Give each centred place the weight $\frac12$ and every other place the weight $1$, and let
\[
 p=\tfrac12|A|+(r-|A|)
\]
be the total weight.

\begin{lemma}\label{count}
For every $q\ge1$ there is a constant $C$, depending on $q$, $r$, the $j_i$ and $\sup|\Psi|$, with
$\E|T_n(\Psi)|^{2q}\le Cn^{2pq}$. For $q=1$ one can take $C=C'\|\Psi\|_2^2$, where $C'$ depends only
on $r$ and the $j_i$ and the norm is that of $L^2$ for the product law of the blocks.
\end{lemma}
\begin{proof}
Expand the power into $2q$ copies of the sum. A term is the mean of a product of $2q$ values of
$\Psi$ with $2qr$ blocks. Join two blocks if they share a variable. If a centred block is joined to no
other block, the mean over it is zero and the term vanishes. In the remaining terms every
connected component either contains a block that is not centred or contains at least two blocks. So its
total weight is at least one, and there are at most $2q\,p$ components. The number of
choices of positions with a given pattern of components is at most a constant times $n$ to the number of components.
This gives the first claim. For $q=1$ bound each term by the Cauchy--Schwarz inequality. Each of the two
values of $\Psi$ has second moment $\|\Psi\|_2^2$, since the blocks in it are independent.
\end{proof}

The bound also holds if one or more blocks are kept at fixed positions, or if $\Psi$ depends on an additional fixed block that shares no variable with the others.
A fixed block has weight $0$. The proof bounds the terms one by one. So the same bounds hold if the sum is restricted to any set of positions for which the blocks of one term share no variable.

We now describe the limits. For a bounded function $\varphi$ of a piece $\zeta=(\xi,\xi',\eta)$ with $\E\varphi(\zeta)=0$ let
\begin{equation}\label{star}
 g_\varphi(x)=\E\,\varphi(x,\xi',\eta),\qquad \varphi^*(\zeta)=\varphi(\zeta)-g_\varphi(\xi)+g_\varphi(\xi').
\end{equation}
If there are no variables $\xi_k$, then $\varphi^*=\varphi$. Let $\nu$ be the law of $\zeta$ and let $\beta$ be Gaussian white noise on $[0,1]\times\{\zeta\}$ with intensity
$dt\,\nu(d\zeta)$. Put $B_t(\varphi)=\int_0^t\!\int\varphi^*(\zeta)\,\beta(ds,d\zeta)$. These are Brownian motions in $t$ with covariance
$\E B_s(\varphi)B_t(\psi)=\min(s,t)\,\E\varphi^*(\zeta)\psi^*(\zeta)$. For a bounded function $\Psi$ of
$|A|$ pieces, centred in each, let
\begin{equation}\label{J}
 J(\Psi)=\int_{0<t_1<\dots<t_r<1}\int\Psi^*\bigl((z_i)_{i\in A}\bigr)\prod_{i\in A}\beta(dt_i,dz_i)\prod_{i\notin A}dt_i ,
\end{equation}
where $\Psi^*$ is obtained by applying $*$ in each argument. This is a multiple Wiener integral of
order $|A|$, and
\begin{equation}\label{iso}
 \E J(\Psi)^2\le C\|\Psi\|_2^2 ,\qquad J(\Psi)=0\iff\Psi^*=0 .
\end{equation}
Indeed, integrating out the $t_i$ with $i\notin A$ leaves the kernel $\Psi^*$ times a function of the
other times that is positive on the simplex.

\begin{proposition}\label{limit}
Let the centred blocks of $\Psi$ have length one, and let $\Psi^\circ$ be the mean of $\Psi$ over all
blocks that are not centred. Then $n^{-p}T_n(\Psi)$ converges in distribution, with all moments, to $J(\Psi^\circ)$. The convergence is
joint for finitely many $\Psi$.
\end{proposition}
\begin{proof}
Moments follow from convergence in distribution and Lemma~\ref{count}. The difference
$\Psi-\Psi^\circ$ is a sum of functions that are centred in at least one more place and have the same sup norm up to a constant. So $T_n(\Psi)-T_n(\Psi^\circ)$ is
$O(n^{p-1/2})$ in $L^2$. We may therefore assume that $\Psi=\Psi^\circ$ is a function of the centred blocks. We may also replace the conditions on the positions by $k_{i+1}\ge k_i+2$ and $k_r\le n-1$. In the terms that are added or removed, two neighbouring places of which at
least one is not centred have bounded distance, or the last place is not centred and lies within a bounded distance of $n$. We treat such a pair as one block of weight at most $1$, and such a last place as one of boundedly many fixed blocks. The total weight drops by at least $\frac12$.

\emph{Products.} Let $\Psi=\prod_{i\in A}\varphi_i$ with bounded $\varphi_i$ of mean zero. Then
$\varphi_i(\zeta_k)=\varphi_i^*(\zeta_k)+g_i(\xi_k)-g_i(\xi_{k+1})$ with $g_i=g_{\varphi_i}$. We replace $\varphi_i$ by
$\varphi_i^*$ for one $i$ at a time. In the error term the sum over $k_i$ telescopes. With the neighbouring positions fixed, $k_i$ runs from $k_{i-1}+2$ to
$k_{i+1}-2$, and the sum is zero if $k_{i+1}\le k_{i-1}+3$ and $g_i(\xi_{k_{i-1}+2})-g_i(\xi_{k_{i+1}-1})$ otherwise. The first term depends on a variable next to the block at $k_{i-1}$
and independent of it. Together they form one block of length two. It is centred since $\E g_i(\xi)=0$. The place $i$, of weight $\frac12$, has disappeared, and the weight of place $i-1$
has not increased. If $i=1$, the first term is $g_1(\xi_1)$, a fixed block. The second term is treated in the same way. So each replacement changes $T_n$ by $O(n^{p-1/2})$ in $L^2$.

Now $\varphi_i^*(\zeta_k)$, $k\ge1$, is a bounded stationary martingale difference sequence for the $\sigma$-fields generated by
$\xi_1,\dots,\xi_{k+1},\eta_1,\dots,\eta_k$, because $\E\varphi_i^*(x,\xi',\eta)=g_i(x)-g_i(x)+\E g_i(\xi')=0$ for every $x$. The martingale central limit theorem gives joint
convergence of $n^{-1/2}\sum_{k\le nt}\varphi_i^*(\zeta_k)$ to $B_t(\varphi_i)$, see \cite[Theorem~18.2]{billingsley}. The iterated sums
\[
 U^{(i)}_k=\sum_{l\le k}U^{(i-1)}_{l-2}\,\varphi^*_i(\zeta_l)\ (i\in A),\qquad U^{(i)}_k=\sum_{l\le k}U^{(i-1)}_{l-2}\ (i\notin A),
\]
with $U^{(0)}_k=1$ for all $k$ and $U^{(i)}_k=0$ for $k\le0$, $i\ge1$, are discrete stochastic integrals of predictable processes and Riemann sums. The integrators are the normalized martingales, whose brackets have bounded means, and the normalized time, whose total variation is bounded, as that theorem requires. By induction on $i$ and the theorem of Kurtz and Protter \cite[Theorem~2.2]{kp}, the
normalized processes $U^{(i)}_{\lfloor nt\rfloor}$ converge, jointly with the martingales, to the corresponding iterated integrals. The shift
from $l$ to $l-2$ is negligible because the limits are continuous. At $i=r$ and $t=1$ this is the claim, since $U^{(r)}_n$ differs from the normalized sum only by terms with a place within a bounded distance of $n$, which are negligible by Lemma~\ref{count}.

\emph{General $\Psi$.} Finite sums of products of bounded functions are dense in $L^2$. Subtracting means in
each centred variable is a contraction in $L^2$, so $\Psi$ is a limit in $L^2$ of sums $\Psi_\varepsilon$ of products as above. By
Lemma~\ref{count} with $q=1$, $n^{-p}(T_n(\Psi)-T_n(\Psi_\varepsilon))$ is small in $L^2$ uniformly in $n$, and by \eqref{iso} so is
$J(\Psi)-J(\Psi_\varepsilon)$. This gives the convergence for $\Psi$ \cite[Theorem~3.2]{billingsley}. The argument is the same for finitely many $\Psi$.
\end{proof}

\sect{Proof of Theorem~\ref{main}}\label{proof}

\paragraph{Part (a).}
In \eqref{factors} the factor $a_k=a(\zeta_k)$ has degree one and the factor $d$ has degree two. We expand the product. The value of $\Phi$ is zero on terms of total degree more than $2m$, so
\begin{equation}\label{expand}
 v(K_n)=\sum_{s\ge0}\ \sum_{1\le k_1<\dots<k_s\le n}\ \sum\ \Phi\bigl(f_1\otimes\cdots\otimes f_s\bigr),
\end{equation}
where the last sum is over the choices $f_i\in\{a_{k_i},d\}$ of total degree at most $2m$. Group the positions $k_1,\dots,k_s$ into maximal runs of consecutive integers. A run of $j$ positions that starts at $k$
involves the variables of the block of length $j$ at $k$, and the blocks of different runs share no variable, except that
runs containing $1$ and $n$ are joined through $\xi_{n+1}=\xi_1$. So, apart from the terms with $k_s=n$, the sum \eqref{expand} is a finite sum of ordered sums $T_n(\Psi)$ as in Section~\ref{sums}, with
one block for each run. A run that consists of a single factor $a_k$
is a centred block. Its weight is $\frac12$, half of its degree. Every other
run has degree at least two and weight at most one. So the weight of a run is at most half its degree, and
\begin{equation}\label{power}
 p\le\tfrac12(\text{total degree})\le m .
\end{equation}
The terms with $k_s=n$ contain one or two fixed runs. Conditionally on their variables, the remaining sum has weight at most $m-\frac12$, and it
is $O(n^{m-1/2})$ in every $L^{2q}$.

By Proposition~\ref{limit}, $v(K_n)/n^m$ converges in distribution, with all moments, to the sum $L_v$ of the $J(\Psi^\circ)$ over the
patterns with $p=m$. The convergence is joint in $v$. This proves (a).

\paragraph{Part (b).}
In \eqref{power} we have $p=m$ only if the total degree is $2m$ and every run has weight equal to half its degree. So every run is a single factor $a_k$, or it has degree two and is not centred.
A run of degree two is a single $d$ or $a_k\otimes a_{k+1}$. The means of the two kinds of runs add up to
\begin{equation}\label{e}
  e=d+\E\bigl[a(\zeta_1)\otimes a(\zeta_2)\bigr],\qquad \zeta_1=(\xi_1,\xi_2,\eta_1),\ \zeta_2=(\xi_2,\xi_3,\eta_2).
\end{equation}
Hence $L_v=\sum_J\mathcal J(\Phi(w^J))$ with $J$ as in Theorem~\ref{main}(b),
where $\mathcal J(\cdot)$ is the limit that Proposition~\ref{limit} denotes by $J(\cdot)$ and $w^J$ is the product that has the factor $e$ at the places $i,i+1$ for each pair in $J$ and a factor $a(\zeta)$ at every single place.

In all these products the total degree is exactly $2m$, and $\Phi$ is given by \eqref{closed}. We write $f\equiv f'$ if replacing $f$ by $f'$ in a product of degree $2m$ does not change the value of $\Phi$. By \eqref{meanloop} we have $\kappa\equiv0$. By \eqref{closed} a combination of loops matters only as a $1$-cycle, through its linking numbers with loops at other places. In particular $c(\rev\zeta)\equiv-c(\zeta)$, compare Lemma~\ref{reverse}. For the two factors of a pair $\{i,i+1\}$ the linking number of the one with the other does not matter, since $W_v(D_P)=0$ if $P$ contains $\{i,i+1\}$. Let
\[
 G(x)=\E\,c(x,\xi',\eta),\qquad c^*(\zeta)=c(\zeta)-G(\xi)+G(\xi').
\]
So $a^*\equiv c^*$ for the operation $*$ in \eqref{star}, and $\E G(\xi)=\kappa\equiv0$. Since $\rev\zeta$ has the law $\nu$, we also have $\E[c(\zeta)\mid\xi']\equiv-G(\xi')$.

\begin{lemma}\label{square}
$e\equiv\frac12\,\E\,c^*(\zeta)\otimes c^*(\zeta)$.
\end{lemma}
\begin{proof}
Put $q=\E\,G(\xi)\otimes G(\xi)$. We have $d\equiv\frac12\E\,c(\zeta)\otimes c(\zeta)$. Conditioning on $\xi_2$ gives $\E\,a(\zeta_1)\otimes a(\zeta_2)\equiv-q$. So $e\equiv\frac12\E\,c(\zeta)\otimes c(\zeta)-q$. In the expansion of $\E\,c^*(\zeta)\otimes c^*(\zeta)$ the four products of $c(\zeta)$ with $-G(\xi)$ or $G(\xi')$ are $\equiv-q$ each, the products $G(\xi)\otimes G(\xi)$ and $G(\xi')\otimes G(\xi')$ have mean $q$ each, and the two mixed products of $G(\xi)$ and $G(\xi')$ have mean $\equiv0$. The sum is $\E\,c(\zeta)\otimes c(\zeta)-2q$.
\end{proof}

As a $1$-cycle $c^*(\zeta)$ is the mean of the loops $c(\zeta,\rho)$ in \eqref{Lambda}. For petals $c^*=c$. In the other two models we need the linking number of $c^*(\zeta)$ with loops at other places only. For this the two end points of a loop on $I$ may be moved to one point of $I$ between them, because the loops at other places stay away from the triangle or strip between the old and the new position. The points for different places remain different. The three loops in $c^*(\zeta)$ stand at the same place and have the same point $p$. For polygons
\[
 c(\xi,\xi')-c(\xi,\rho)+c(\xi',\rho)=[\xi,\xi']+[\xi',\rho]+[\rho,\xi]
\]
as $1$-chains, because the edges at $p$ cancel. The result does not depend on $p$. For grids the two segments that join the rectangle to $p$ cancel except for the side on the line $y=0$, and the cycle $c(x,x',y)$ is the boundary of the rectangle $[x,x']\times[0,y]$. So $c(X,X',Y)-c(X,\rho_X,\rho)+c(X',\rho_X,\rho)$ is the boundary of $[X,X']\times[\rho,Y]$ for all $\rho_X$. In each case the linking number of $c^*(\zeta)$ and $c^*(\zeta')$ is $\Lambda(\zeta,\zeta')$.

By \eqref{J} the kernel of $\mathcal J(\Phi(w^J))$ is obtained from $\Phi(w^J)$ by replacing $a(\zeta)$ by $a^*(\zeta)\equiv c^*(\zeta)$ at the single places. At the pairs we use Lemma~\ref{square}. By \eqref{closed} the kernel is $2^{-|J|}\overline{\mathcal K}{}_v^J$. This proves \eqref{limitformula}. A multiple Wiener integral of positive order has mean zero, so only $J=\{\{1,2\},\{3,4\},\dots\}$ contributes to $\E L_v$. Then $b=m$ and the simplex has volume $1/m!$, which gives \eqref{meanformula}.

\paragraph{Petals and grids.}
For distinct numbers let
$I(a,b;a',b')=\frac12\bigl(\sgn(b-a')-\sgn(b-b')-\sgn(a-a')+\sgn(a-b')\bigr)$. This is $\pm1$ if the pairs $\{a,b\}$, $\{a',b'\}$
separate each other on the line, and $0$ otherwise. In a petal diagram the strands $i<j$ cross with the orientation sign $(-1)^{i+j}$. Counting crossings with signs gives
$\Lambda=\pm I(X,Y;X',Y')$ with a fixed sign, where $(X,Y)$ and $(X',Y')$ are the heights of the two loops in the order of travel. The linking number of the boundaries of two rectangles in a grid is, up to a fixed sign, the product of the values of $I$ for the two
coordinates. Taking the mean over $\rho$ and $\rho'$ gives
\begin{equation}\label{gridkernel}
 \Lambda(\zeta,\zeta')=-\Bigl(Y-Y'-\tfrac12\sgn(Y-Y')\Bigr)\,I(X,X_+;X',X_+')
\end{equation}
for $\zeta=(X,X_+,Y)$ and $\zeta'=(X',X_+',Y')$.

\begin{proposition}\label{spectrum}
The nonzero eigenvalues of the operator with kernel $\Lambda$ are $\frac{i}{\pi k}$, $k\in\Z\setminus\{0\}$, for petals and $\frac1{2\pi^2kl}$, $k,l\in\Z\setminus\{0\}$, for grids, with multiplicities as listed. In both models all numbers $\tau(P)$ are rational.
\end{proposition}
\begin{proof}
Let $f_k(x)=e^{2\pi ikx}$ on $[0,1]$. Since $\int_0^1\sgn(x-x')f_k(x')\,dx'=(f_k(x)-1)/(\pi ik)$ and $\int f_k=0$, the function $f_k(X)-f_k(Y)$ is an eigenfunction of $I$ with eigenvalue $-1/(\pi ik)=i/(\pi k)$. These functions span the space of all $f(X)-f(Y)$, and $I$ is zero on its complement. The kernel $y-y'-\frac12\sgn(y-y')$ is the function
$-\sum_{k\ne0}f_k(y-y')/(2\pi ik)$, so its eigenvalues are $-1/(2\pi ik)$. The eigenvalues for grids are $-1$ times the products $\frac{-1}{2\pi ik}\cdot\frac{-1}{\pi il}$.

The chords of $P$ and the pairs $\{2s-1,2s\}$ form cycles, and $\tau(P)$ is up to sign the product of the traces of $\Lambda^r$ over the cycles, where $r\ge2$ is the number of chords in the cycle. These traces vanish for odd $r$. For even $r$ they are
$2(-1)^{r/2}\zeta(r)\pi^{-r}$ for petals and $4\zeta(r)^2(2\pi^2)^{-r}$ for grids, which are rational.
\end{proof}

\begin{lemma}\label{rank}
In each model the integral operator with kernel $\Lambda$ on $L^2(\nu)$ has infinite rank.
\end{lemma}
\begin{proof}
For petals and grids this is Proposition~\ref{spectrum}. For polygons suppose the rank is $R$. Then the kernel equals a sum of $R$ products $g_i(z)h_i(z')$ almost everywhere. Sample $N>12R+8$ independent vertices. Almost surely they give a straight embedding of the complete graph. The product expansion holds for every pair of directed edges with four distinct indices, a finite list of almost sure events. For disjoint oriented triangles $T,U$ we have
\[
 \lk(T,U)=\sum_{e\in T}\sum_{e'\in U}\Lambda(e,e').
\]
Indeed, close the edges of $T$ with a common auxiliary vertex and the edges of $U$ with another, independently sampled. The added sides cancel as chains on each side. Take expectations. Thus any matrix of triangle linking numbers with disjoint row and column vertex sets has real rank at most $R$. Its rank modulo two is no larger, since its entries are integers.

Here is a parity argument. Take a largest invertible minor $M=([A_i,B_j])$ of order $r\le R$ among these matrices modulo two, writing $[T,U]$ for the mod-two linking number. Remove the at most $6r$ vertices of the chosen triangles. For disjoint triangles on the remaining vertices, maximality gives
$[T,U]=[T,B]M^{-1}[A,U]$ by adjoining a row and a column, with value zero for $r=0$.

Fix four remaining vertices $Q$ and one more $p$. Let $x,y$ vary over the other $h\ge N-6r-5$ vertices. For each of the three splits $ij\mid kl$ of $Q$ form the matrix
$L_{xy}=[ijx,B]M^{-1}[A,kly]$, using triples for triangles. It has rank at most $r$ and equals $[ijx,kly]$ for $x\ne y$. For such $x,y$, the sum of the entries of $L+L^{\mathsf T}$ at $(x,y)$ over the three splits counts six of the ten terms of Conway--Gordon \cite{cg} on $Q\cup\{x,y\}$. The other four sum to
$\sum_{i\in Q}[ixy,Q\setminus\{i\}]=u(x)+u(y)$, where $u(x)=\sum_{i\in Q}[ipx,Q\setminus\{i\}]$. Indeed $ixy=ipx+ipy+pxy$ and the four faces of $Q$ sum to zero as chains modulo two. The matrix expressions vanish on the diagonal. By parity their sum is one off the diagonal. That matrix has rank at least $h-1$, so $h-1\le6r+2$. This contradicts $N>12R+8$.
\end{proof}

\begin{lemma}\label{independent}
Let $\Lambda\in L^2(\nu\otimes\nu)$ be real, symmetric or antisymmetric, with infinite rank. Then the functions
$\prod_{(i,j)\in P,\,i<j}\Lambda(z_i,z_j)$, for the pairings $P$ of $\{1,\dots,2m\}$, are linearly independent.
\end{lemma}
\begin{proof}
By the spectral theorem $L^2(\nu)$ is an orthogonal sum of the kernel of the operator and of invariant subspaces $H_1,H_2,\dots$ of dimension one or two on which it is not zero. There are infinitely
many of these. Choose $x_a,y_a\in H_a$ with $\langle\Lambda,x_a\otimes y_a\rangle\ne0$. Let $P_0$ be a pairing. Give each pair $(i,j)$, $i<j$, of $P_0$ its own
index $a$, and put $\theta_i=x_a$, $\theta_j=y_a$. The integral of the product for $P$ against
$\prod_i\theta_i(z_i)$ is $\prod_{(i,j)\in P}\langle\Lambda,\theta_i\otimes\theta_j\rangle$. Since the $H_a$ are invariant and orthogonal, this vanishes unless each pair of $P$ is a pair of $P_0$. So it is nonzero for $P=P_0$ and zero otherwise.
\end{proof}

\paragraph{Part (c).}
If $W_v\ne0$, some $W_v(D_P)$ is not zero. By Lemmas~\ref{rank} and~\ref{independent} the kernel
$\mathcal K_v^\emptyset$ is not zero. It is the kernel of the component of $L_v$ in the chaos of order $2m$, and by \eqref{iso} this component is not zero. So $L_v$ is not
constant. A nonconstant random variable in a finite sum of Wiener chaoses has a density, by a theorem of Shigekawa \cite{shigekawa}, see also \cite[Theorem~3.1]{npoly}. This completes the proof of Theorem~\ref{main}.

\begin{proof}[Proof of Corollary~\ref{atoms}]
Since the law of $L_v$ has no atoms, convergence in distribution implies
$\sup_x\Pro(v(K_n)/n^m=x)\to0$. This is (a). For (b) take $v=v_2$, which has order two. Its weight system is one on two crossing chords and zero on two parallel chords. So $\mathcal K_{v_2}^\emptyset=\Lambda(\zeta_1,\zeta_3)\Lambda(\zeta_2,\zeta_4)$, and $L_{v_2}$ has a density as soon as $\Lambda$ is not zero. For polygons $\|\Lambda\|^2\ge\frac1{90}$ by Proposition~\ref{links}(a). The probability of a fixed knot $K$ is at most $\Pro(v_2(K_n)=v_2(K))$, which tends to zero. By the formula of Polyak and Viro \cite{pv} $v_2$ is a sum of signs over certain pairs of crossings of a diagram, so $|v_2(K)|$ is at most the square of the crossing number of $K$. Choose $\delta$ such that $\Pro(|L_{v_2}|\le\delta^2)<\varepsilon$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{links}]
For every point $\rho$ the $1$-cycle $K_n$ is the sum of the triangles $\xi_k\xi_{k+1}\rho$. So $\lk(K_n,K'_{n'})=\sum_{k,l}\Lambda(\zeta_k,\zeta_l')$. The triangle $x\xi\rho$ changes its orientation if $\xi$ and $\rho$ are exchanged. Hence the mean of $\Lambda(\zeta,\zeta')$ over one vertex of $\zeta$ or of $\zeta'$, with all other vertices fixed, is zero. For $n\ge3$ two different edges of the polygon have at most one common vertex. So the terms of the double sum are uncorrelated, which gives the formula in (a). For the bound take $n=n'=3$. One triangle crosses the flat triangle bounded by the other in at most two points, and if there are two, they have opposite signs. So the linking number is $0$ or $\pm1$, and $9\|\Lambda\|^2$ is the probability $p$ that it is not zero. Let $x_1,\dots,x_6$ be independent of law $\mu$. Almost surely no four of them lie in a plane, so the segments between them form an embedded complete graph. By the theorem of Conway and Gordon \cite{cg} the sum of the linking numbers of the ten pairs of disjoint triangles in this graph is odd. So at least one pair is linked. All ten pairs have the same law. Hence $10p\ge1$ and $\|\Lambda\|^2\ge\frac1{90}$.

Let $\varphi_j$ be orthonormal eigenfunctions, $\Lambda=\sum_j\lambda_j\,\varphi_j\otimes\varphi_j$. They are bounded, since $\lambda_j\varphi_j=\int\Lambda(\cdot,\zeta')\varphi_j(\zeta')\,\nu(d\zeta')$, and their mean over one vertex is zero. So $\varphi_j^*=\varphi_j$, and $n^{-1/2}\sum_k\varphi_j(\zeta_k)$ converge jointly to independent standard normal variables. If the sum over $j$ is truncated at $R$, the error in $\lk/\sqrt{nn'}$ has second moment $\sum_{j>R}\lambda_j^2$ by the argument for (a). This gives (b), because $\E e^{iu\lambda gg'}=(1+\lambda^2u^2)^{-1/2}$.

In \eqref{meanformula} for $v_2$ only the pairing with the chords $\{1,3\},\{2,4\}$ contributes, and $\tau(P)=\E\Lambda(\zeta_1,\zeta_2)^2$. This is (c). For (d) note that \eqref{limitformula} is built from $\Lambda$ by products and integrations. An orthogonal map between the closed ranges of two symmetric operators with the same nonzero eigenvalues and multiplicities carries one kernel into the other and white noise into white noise. So the law of $L_v$ depends only on the eigenvalues of $\Lambda$ and their multiplicities. A reflection changes the sign of $\Lambda$. If $\mu$ is invariant, $\lambda$ and $-\lambda$ have the same multiplicity, so the numbers $\lambda_j^2$ with their multiplicities determine the spectrum. They are determined by the zeros of the entire function $\prod_j(1+\lambda_j^2u^2)$.
\end{proof}

\begin{remark}
The proof of parts (a) and (b) of Theorem~\ref{main} uses little about the models. The curve is a product of loops made from independent variables, a loop
and its reverse have the same law, and a loop followed by its reverse can be withdrawn. The same proof applies to links with several components
built in this way. Part (c) also needs that the operator with kernel $\Lambda$ has infinite rank, which has to be proved for each model.
\end{remark}

\sect{Random braids}\label{braidsec}

Let $\PB_N$ be the pure braid group on $N$ strands, $\R[\PB_N]$ its group ring and $I$ the augmentation ideal. The group is generated by elements $A_{ij}$, $i<j$, in which
strands $i$ and $j$ make one full twist, and $I$ is generated as a two-sided ideal by the $A_{ij}-1$. The classes of these elements form a basis of $I/I^2=H_1(\PB_N;\R)$. Let $g$ be a braid whose closure
is a knot, let $v$ have order at most $m$, and put $f_g(p)=v(\widehat{pg})$ for $p\in\PB_N$, extended linearly.

\begin{lemma}\label{ideal}
The functional $f_g$ vanishes on $I^{m+1}$, and $f_g\bigl((A_{\alpha_1}-1)\cdots(A_{\alpha_m}-1)\bigr)=W_v(D)$, where $D$ is the chord
diagram on the closure of $g$ with chords at heights $1,\dots,m$ that join the strands $\alpha_1,\dots,\alpha_m$.
\end{lemma}
\begin{proof}
The element $A_{ij}$ is conjugate to $\sigma_i^2$, and $\sigma_i^2-1=\sigma_i(\sigma_i-\sigma_i^{-1})$ is the difference of the two resolutions of one double point.
A product of $r$ factors $A_\alpha-1$, with braids in between, is therefore a singular braid with $r$ double points. For $r=m+1$ the value of $v$ is zero, and for $r=m$ it depends only on the chord diagram.
\end{proof}

Let $\mathcal A$ be the algebra $\bigoplus_{d\le m}I^d/I^{d+1}$ and let $x_\alpha\in\mathcal A$ be the class of $A_\alpha-1$. By Kohno \cite{kohno85} there is an isomorphism of filtered algebras $\R[\PB_N]/I^{m+1}\to\mathcal A$ that is the identity on the quotients $I^d/I^{d+1}$. We identify the two algebras by it and write $x^{(d)}$ for the part of $x\in\mathcal A$ of degree $d$. An element $x$ with $x^{(0)}=1$ has a logarithm in $\mathcal A$.

\begin{proof}[Proof of Theorem~\ref{braids}]
Let $s_1,s_2,\dots$ be the letters and let $\pi_k$ be the permutation of $w_k=s_1\cdots s_k$. This is a random walk on the symmetric group with the uniform law as stationary law. For a braid $w$ let $[w]\in H_1$ be the vector whose coordinate $[w]_{ij}$ is half the sum of the signs of the crossings between strands $i$ and $j$. For pure braids this is the class in $H_1$. Choose a braid $s_\pi$ for every permutation $\pi$, with $s_{\mathrm{id}}=1$, and put $u_\pi=\exp[s_\pi]\in\mathcal A$. Then $w_k=Z_ks_{\pi_k}$ with $Z_k\in\PB_N$. Let $\widehat Z_k=Z_ku_{\pi_k}\in\mathcal A$. Then $\widehat Z_k^{(1)}=[w_k]$ and
\begin{equation}\label{increments}
 \widehat Z_k=\widehat Z_{k-1}\,x(\pi_{k-1},s_k),\qquad x(\pi,s)=u_\pi^{-1}\,(s_\pi\,s\,s_{\pi'}^{-1})\,u_{\pi'},
\end{equation}
where $\pi'$ is the permutation of $s_\pi s$. Write $x(\pi,s)=\exp\lambda(\pi,s)$. The increments take finitely many values. The first part $\lambda^{(1)}(\pi,s)$ is $\pm\frac12x_\alpha$, where $\alpha$ is the pair of strands that cross and $\pm1$ is the sign of the letter. Its mean over $s$ is zero for every $\pi$. By \eqref{increments}
\begin{equation}\label{recursion}
 \widehat Z_k^{(d)}=\sum_{l\le k}\sum_{j=1}^d\widehat Z_{l-1}^{(d-j)}\,x(\pi_{l-1},s_l)^{(j)}\qquad(d\ge1).
\end{equation}

\emph{Bounds.} For all $q\ge2$ and $d\le m$ there is a constant $C$ with
\begin{equation}\label{maximal}
 \Bigl\|\max_{k\le\ell}\bigl|\widehat Z_k^{(d)}\bigr|\Bigr\|_{L^q}\le C\,\ell^{d/2}\qquad(\ell\ge1).
\end{equation}
This is clear for $d=0$. Suppose it holds in all degrees below $d$. In \eqref{recursion} the terms with $j=1$ form a martingale in $k$. By the Burkholder--Davis--Gundy inequality the $L^q$ norm of its maximum is at most a constant times $\ell^{1/2}\ell^{(d-1)/2}$. The terms with $j\ge2$ are at most $\ell$ terms of size $\ell^{(d-j)/2}$ in $L^q$. This proves \eqref{maximal}.

\emph{The limit.} By the ergodic theorem for the chain $\pi_k$ and the martingale central limit theorem, $\ell^{-1/2}\sum_{l\le\ell t}\lambda^{(1)}(\pi_{l-1},s_l)$ converges to $B(t)=\sum_\alpha B_\alpha(t)x_\alpha$ with independent Brownian motions $B_\alpha$ of variance $\frac14\binom N2^{-1}=1/(2N(N-1))$, because each pair of strands crosses with the same frequency. In the same way $\ell^{-1}\sum_{l\le\ell t}x(\pi_{l-1},s_l)^{(2)}$ converges to $t\,h$, where $h$ is the mean of $x(\pi,s)^{(2)}=\frac12\lambda^{(1)}(\pi,s)^2+\lambda^{(2)}(\pi,s)$ for a uniform permutation $\pi$ and an independent letter $s$. The sums with $j\ge3$ in \eqref{recursion} are negligible. So by \eqref{recursion}, induction on $d$ and the theorem of Kurtz and Protter \cite[Theorem~2.2]{kp}, whose condition holds because the brackets of the martingales have bounded means and the sums $\ell^{-1}\sum x^{(2)}$ have bounded total variation, the processes $\ell^{-d/2}\widehat Z^{(d)}_{\lfloor\ell t\rfloor}$ converge jointly to the parts of degree $d$ of the solution of the It\^o equation $dZ=Z\,(dB+h\,dt)$, $Z(0)=1$.

The map $(\pi,s)\mapsto(\pi',s^{-1})$ preserves the law of $(\pi,s)$, and $x(\pi',s^{-1})=x(\pi,s)^{-1}$ by \eqref{increments}. So $\lambda^{(2)}$ has mean zero, and $h=\frac12\E\lambda^{(1)}(\pi,s)^2=\frac12\E B(1)^2$. This is exactly the correction that turns the equation into $dZ=Z\circ dB$. Hence
\begin{equation}\label{series}
 Z(1)^{(m)}=\sum_{\alpha_1,\dots,\alpha_m}x_{\alpha_1}\cdots x_{\alpha_m}\int_{0<t_1<\dots<t_m<1}\circ\,dB_{\alpha_1}(t_1)\cdots\circ dB_{\alpha_m}(t_m).
\end{equation}

\emph{The final permutation.} Let $\ell_0=\ell-\lfloor\sqrt\ell\rfloor$. Then $\widehat Z_\ell=\widehat Z_{\ell_0}Y$, and \eqref{maximal} for the walk that starts at time $\ell_0$ shows that $Y^{(d)}$ is $O(\ell^{d/4})$ in every $L^q$. So $\ell^{-m/2}(\widehat Z_\ell^{(m)}-\widehat Z_{\ell_0}^{(m)})\to0$ in $L^q$. Given the first $\ell_0$ letters, the law of $\pi_\ell$ converges to the uniform law on the permutations of the parity of $\ell$. So $\pi_\ell$ is asymptotically independent of $\ell^{-m/2}\widehat Z_\ell^{(m)}$, and we may condition on it. Let $\pi_\ell=\pi$ be an $N$-cycle. Then
\[
 v(\widehat w_\ell)=f_{s_\pi}\bigl(\widehat Z_\ell\,u_\pi^{-1}\bigr),
\]
and by \eqref{maximal} $\ell^{-m/2}v(\widehat w_\ell)$ differs from $f_{s_\pi}(\ell^{-m/2}\widehat Z_\ell^{(m)})$ by $O(\ell^{-1/2})$ in $L^q$. By Lemma~\ref{ideal} and \eqref{series} it converges, with all moments, to the sum in \eqref{braidlimit}, with the chord diagrams on the closure of $s_\pi$. Relabel the strands in the order in which the knot passes through them. This does not change the law of the family $(B_\alpha)$, and it gives \eqref{braidlimit} for every $\pi$.
\end{proof}

\begin{proposition}\label{lawN}
Let $n_{\alpha\beta}=1$ if a chord joining the arcs in $\alpha$ at height one and a chord joining the arcs in $\beta$ at height
two cross, and $0$ otherwise. Put $S=\frac12(n+n^T)$, $R=n-n^T$ and $\kappa=1/(2N(N-1))$. The limit law of $v_2(\widehat w_\ell)/\ell$ has the characteristic function
\[
 u\longmapsto\det\Bigl(\cosh Q-iu\kappa\,\frac{\sinh Q}{Q}\,S\Bigr)^{-1/2},\qquad Q^2=-\Bigl(\frac{u\kappa}2\Bigr)^2R^2,
\]
where the branch of the root is continuous and equal to $1$ at $u=0$. Its mean is $\frac18$. For $N=3$ it equals
\[
 \Bigl(1-\frac{iu}6\Bigr)^{-1/2}\Bigl(\cosh\frac u{8\sqrt3}-\frac i{\sqrt3}\sinh\frac u{8\sqrt3}\Bigr)^{-1}.
\]
\end{proposition}
\begin{proof}
The weight system of $v_2$ is $1$ on two crossing chords and $0$ on two parallel ones. So the limit is
$\int B^Tn\circ dB=\frac12B(1)^TSB(1)+\frac12\int B^TR\,dB$. Write $B=\sqrt\kappa\,b$ with a standard Brownian motion $b$. L\'evy's area
formula \cite{yor} gives
\[
 \E\Bigl[e^{\frac{iu\kappa}2\int b^TR\,db}\Bigm|b(1)=x\Bigr]=\det\Bigl(\frac Q{\sinh Q}\Bigr)^{1/2}\exp\Bigl(-\tfrac12x^T(Q\coth Q-1)x\Bigr).
\]
Multiplying by $e^{\frac{iu\kappa}2x^TSx}$ and integrating over the Gaussian law of $x$ gives the determinant. The mean is $\frac\kappa2\operatorname{tr}S=\frac\kappa2\binom N2=\frac18$, because two
chords that join the same two arcs at different heights cross. For $N=3$ order the pairs as $12,13,23$. Then
\[
 n=\begin{pmatrix}1&1&0\\0&1&1\\1&0&1\end{pmatrix},\qquad S=\tfrac12\bigl(\mathbf 1+\mathbf J\bigr),
\]
where $\mathbf 1$ is the identity and $\mathbf J$ the all-ones matrix. The matrices $S$ and $R$ commute. On the line spanned by $(1,1,1)$ we have $S=2$ and $R=0$. On its complement $S=\frac12$ and
$-R^2=3$. With $\kappa=\frac1{12}$ this gives the formula.
\end{proof}

The first factor for $N=3$ is the characteristic function of $\frac1{12}G^2$. The second factor equals $\cos\frac\pi6/\cos(\frac\pi6+\frac{iu}{8\sqrt3})$. The function
$4\sqrt3/\cosh(4\sqrt3\,\pi x)$ is a density with characteristic function $1/\cosh(u/(8\sqrt3))$. Multiplying it by $\cos\frac\pi6\,e^{4\pi x/\sqrt3}$ gives the density
of $Y$ stated after Theorem~\ref{braids}.

\sect{Two-bridge knots}\label{twobridge}

Let $\mathcal C$ be the following completion of a braid on three strands to a two-bridge link. Add a fourth strand without crossings. Join the starting points in positions $2,3$ and $1,4$ by caps, and the end points in positions $1,2$ and $3,4$. For a pure braid $p$ the result $\mathcal C(p)$ is a knot that runs through the strands $1,2,3,4$ in this order and in alternating directions. Let
$K[b]=\mathcal C(\sigma_1^{2b_1}\sigma_2^{2b_2}\cdots\sigma_2^{2b_{2g}})$. For example, $K[1,1]$ is a trefoil and $K[1,-1]$ is the figure-eight knot. By Schubert's theorem \cite{schubert} a two-bridge knot is determined by an odd number
$p>1$ and an even $q$ prime to $p$ with $|q|<p$, up to $q\mapsto q'$ with $qq'\equiv1$ modulo $p$. The fraction $p/q$ has exactly one continued
fraction $2b_1-1/(2b_2-1/(\cdots))$ with nonzero $b_i$ and it has even length. The change from $q$ to $q'$ reverses the sequence.

\begin{proof}[Proof of Theorem~\ref{two}(a)]
The elements $x=\sigma_1^2$ and $y=\sigma_2^2$ generate a free group $F$ in $\PB_3$. As in Lemma~\ref{ideal}, $f(p)=v(\mathcal C(p))$ vanishes on the power $I^{m+1}$ of the augmentation ideal of
$\Q[F]$. The map $x\mapsto e^{e_1}$, $y\mapsto e^{e_2}$ induces an isomorphism from
$\Q[F]/I^{m+1}$ to the tensor algebra $\mathcal T$ of $\Q^2$ truncated above degree $m$ \cite{magnus}. So $f$ is a linear combination, with rational coefficients if $v$ has rational values, of the coefficients of
$e^{b_1e_1}e^{b_2e_2}e^{b_3e_1}\cdots$ in degree at most $m$, and these are the iterated integrals of $\gamma_b$ by the multiplicativity of path signatures \cite{chen}.

For the Conway polynomial take the Seifert surface made by plumbing $2g$ annuli with $b_1,\dots,b_{2g}$ full twists. It exists because neighbouring strands run in opposite directions. Its Seifert matrix $V$ has diagonal entries $b_i$, entries $1$ just above the diagonal and zeros elsewhere, up to a common sign. The
determinant $P_i$ of the first $i$ rows and columns of $t^{1/2}V-t^{-1/2}V^T$, with $z=t^{1/2}-t^{-1/2}$, satisfies $P_i=zb_iP_{i-1}+P_{i-2}$, $P_0=1$, $P_{-1}=0$. This recursion is well known, see \cite{duzhin,kpecker}. Expanding it, the coefficient of $z^{2k}$ in $P_{2g}$ is the sum of
$b_{i_1}b_{i_2}\cdots b_{i_{2k}}$ over $i_1<\dots<i_{2k}$ with $i_1,i_3,\dots$ odd and $i_2,i_4,\dots$ even. Since $dx$ and $dy$ live on
different steps, this is the iterated integral of $dx\,dy\cdots dx\,dy$. For $K[1,1]$ and $K[1,-1]$ it gives $a_2=1$ and $a_2=-1$, as it should.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}(b)]
Let $w$ be a word of length $c-2$ in the letters $\sigma_1$ and $\sigma_2^{-1}$. The diagram $\mathcal C(\sigma_1w\sigma_2^{-1})$ is alternating and reduced, so its link has crossing number $c$ by the theorem of Kauffman, Murasugi and Thistlethwaite \cite{kauffman,murasugi,thistlethwaite}. Send $\sigma_1$ to $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and $\sigma_2^{-1}$ to $\bigl(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\bigr)$, and let $\bigl(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\bigr)$ be the product of these matrices along $w$. The link of the diagram is the two-bridge link $S(p,q)$ with $p=\alpha+\beta+\gamma+\delta$, which is its determinant, and $q=\gamma+\delta$, see \cite{kl}. By the Euclidean algorithm the map $w\mapsto(p,q)$ is a bijection from the words of all lengths to the pairs of coprime integers $0<q<p$. So every two-bridge link except the trivial link with two components has such a diagram. The reversed word has the matrix $\bigl(\begin{smallmatrix}\delta&\beta\\\gamma&\alpha\end{smallmatrix}\bigr)$. It gives the same $p$ and $q'=\alpha+\gamma$, and $qq'=\gamma p+1$. By Schubert's theorem \cite{schubert} the links $S(p,q)$ and $S(p,q')$ are the same exactly when $q'\equiv q^{\pm1}$ modulo $p$. Hence two words give the same link exactly when they are equal or
reverses of each other, and the two-bridge links with crossing number $c$ are the links of the words of length $c-2$. Palindromes form a fraction $O(2^{-c/2})$ of all words. So up to an error of this size in total variation, $K_c$ is the knot of a word $w$ of
$c-2$ independent letters uniform in $\{\sigma_1,\sigma_2^{-1}\}$, conditioned on the event that the
result is a knot. Both knots have crossing number $c$, so $|v|$ is at most a constant times $c^m$ on them \cite{bn}, and this error does not affect the limits of the moments. We follow the proof of Theorem~\ref{braids} with $p\mapsto v(\mathcal C(pg))$ in place of $f_g$, where $g$ runs over the permutations that occur. The fixed first and last letters change only a bounded number of factors.

The full twist of the three strands generates the centre of $\PB_3$ and does not change the completed link, and $\PB_3$ is the product of its centre and $F$. So we may work modulo the centre, with $\mathcal T$ in place of $\mathcal A$. The space $H_1$ is replaced by the plane $H=H_1/\langle e_{12}+e_{13}+e_{23}\rangle$, where $e_{ij}=e_{ji}$ is the class of $A_{ij}$, and $e_1=e_{12}$, $e_2=e_{23}$. In Lemma~\ref{ideal} a chord between strands that run in opposite directions now gets a sign $-1$.

The letters are not symmetric, and we need a new choice of $u_\pi$. Let the three strands be in the order $(i,j,k)$ from left to right. A letter $\sigma_1$ adds $\frac12e_{ij}$ to $[w]$ and leads to the order $(j,i,k)$. A letter $\sigma_2^{-1}$ adds $-\frac12e_{jk}$ and leads to the order $(i,k,j)$. Let $\chi(i,j,k)=\frac12(e_{ij}-e_{jk})\in H$. The change of $[w]+\chi$ for $\sigma_1$ is
\[
 \tfrac12e_{ij}+\tfrac12(e_{ij}-e_{ik})-\tfrac12(e_{ij}-e_{jk})=\tfrac12(e_{ij}+e_{jk}-e_{ik})=-e_{ik},
\]
and for $\sigma_2^{-1}$ it is $e_{ik}$. So $[w]+\chi$ is a martingale. We put $u_\pi=\exp([s_\pi]+\chi(\pi))$. Then $\widehat Z_k^{(1)}=[w_k]+\chi(\pi_k)$, and \eqref{increments} holds with $\lambda^{(1)}=\mp e_{ik}$, up to the constant factor $\widehat Z_0=u_{\mathrm{id}}$. The bounds and the limit are proved as before. The outer pair $\{i,k\}$ is each of the three pairs with frequency $\frac13$, so the covariance of $B(1)$ is
\[
 \tfrac13\bigl(e_{12}\otimes e_{12}+e_{13}\otimes e_{13}+e_{23}\otimes e_{23}\bigr).
\]
With $e_{13}=-e_{12}-e_{23}$ this is $\frac13\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$ in the basis $e_1,e_2$.

It remains to show that the mean $h'$ of $\lambda^{(2)}(\pi,s)$ is zero. The increments $x(\pi,s)$ are products of exponentials of Lie elements, so $\lambda^{(2)}$ is a Lie element of degree two, a multiple of $[e_1,e_2]$. By \eqref{increments} $x(\pi,s)$ depends only on the elements $\theta_\pi=u_\pi^{-1}s_\pi$. Suppose that other braids $s_\pi$ and other elements $u_\pi=\exp([s_\pi]+\chi(\pi)+\cdots)$ are chosen, where the dots stand for Lie elements of degree at least two. Then $\theta_\pi$ is multiplied on the left by the exponential of a Lie element $\omega_\pi$ of degree at least two, and $\lambda^{(2)}(\pi,s)$ changes by $\omega_\pi^{(2)}-\omega_{\pi'}^{(2)}$. This has mean zero, so $h'$ does not depend on the choices. The braid group has the automorphism $\tau$ with $\sigma_1\mapsto\sigma_2^{-1}$ and
$\sigma_2\mapsto\sigma_1^{-1}$. It preserves the law of the letters. On the orders it acts by $(i,j,k)\mapsto(4-k,4-j,4-i)$, and on $\mathcal T$ by $e_1\mapsto-e_2$, $e_2\mapsto-e_1$, so it carries $\chi$ to $\chi$. Hence $\tau$ carries one system of choices to another, and $\tau(h')=h'$. But $\tau[e_1,e_2]=[e_2,e_1]=-[e_1,e_2]$. So $h'=0$.

The words that give
knots end in four of the six orders. If we number the strands in the order in which the knot runs through them, the chord diagrams and signs are those of $\mathcal C$, and the covariance is the same. So the four limit laws agree with the one for $\mathcal C$. By part (a), the
functional of degree $m$ is the part of length $m$ of the combination of iterated integrals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}(c) and (d)]
By (a) and (b) the limit is $X=\int_0^1B_1\circ dB_2$. We use the computation in Proposition~\ref{lawN} with the covariance
$\Sigma=\frac13\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$. The matrix $S=\frac12\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ becomes $\Sigma^{1/2}S\Sigma^{1/2}$ with the eigenvalues of $\Sigma S$, which are
$\frac12$ and $-\frac16$. The matrix $R=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$ becomes $\sqrt{\det\Sigma}\,R=R/\sqrt3$. So $Q$ is the scalar $u/(2\sqrt3)$, and the determinant is
\[
 \bigl(\cosh Q-i\sqrt3\sinh Q\bigr)\bigl(\cosh Q+\tfrac i{\sqrt3}\sinh Q\bigr)=\cosh2Q-\tfrac i{\sqrt3}\sinh2Q ,
\]
which gives \eqref{casson}. The cumulants of $X$ are the derivatives of $-\frac12\log\cos\theta$ at $\theta=\frac\pi6$, with the factor $3^{-r/2}$ for the
$r$th. So the first three are $\frac16$, $\frac29$ and $\frac4{27}$. By \eqref{casson} the law of $X$ is that of a variable $X_0$ with characteristic
function $\cosh(u/\sqrt3)^{-1/2}$, reweighted by $\sqrt{\cos\frac\pi6}\,e^{\pi x/(2\sqrt3)}$. The density of $X_0$ is even, and
\[
 \int_\R e^{-iyv}(2\cosh v)^{-1/2}dv=\frac{|\Gamma(\frac14+\frac{iy}2)|^2}{2\,\Gamma(\frac12)}
\]
gives the formula for $f$. Numerical integration gives $\Pro(X>0)$.

For (d) let $e_1,e_2$ be the generators of the tensor algebra. The expected series of iterated Stratonovich integrals of $B$ is
$\exp\bigl(\frac13e_1^2+\frac13e_2^2+\frac16(e_1e_2+e_2e_1)\bigr)$. A product of $k$ quadratic words equals $(e_1e_2)^k$ only if every factor is $e_1e_2$, so the coefficient of $(e_1e_2)^k$ is $6^{-k}/k!$. The moments converge by (b).
\end{proof}

\sect{Genus, braid index and chirality}\label{genus}

An invariant of finite type that is not constant has an exact order $m\ge2$. By Corollary~\ref{atoms}(a) it vanishes on $K_n$ with probability tending to zero. So $K_n$ leaves every family of knots on which such an invariant vanishes. Here are three families of this kind. The genus of a knot is the least genus of a Seifert surface, and the braid index is the least number of strands of a braid whose closure is the knot.

\begin{corollary}\label{generic}
Let $K_n$ be a random knot from the petal model, the grid model or any of the polygon models. For all integers $g\ge0$ and $b\ge1$ the probability that $K_n$ has genus at most $g$ tends to zero, and so does the probability that $K_n$ has braid index at most $b$. The probability that $K_n$ is equivalent to its mirror image tends to zero.
\end{corollary}
\begin{proof}
Let $T$ be a trefoil and $T^{\#N}$ the connected sum of $N$ copies of it.

\emph{Genus.} The Conway polynomial $1+\sum_{k\ge1}a_{2k}(K)z^{2k}$ has degree at most twice the genus of $K$. So $a_{2g+2}$ vanishes on knots of genus at most $g$. It is of finite type: the Conway polynomial $\nabla$ of links satisfies $\nabla_{L_+}-\nabla_{L_-}=z\nabla_{L_0}$, so on a singular knot with $r$ double points it is divisible by $z^r$. It is not constant, since the Conway polynomial of $T^{\#N}$ is $(1+z^2)^N$.

\emph{Braid index.} Let $P_L(v,z)$ be the polynomial of links with $v^{-1}P_{L_+}-vP_{L_-}=zP_{L_0}$ and value $1$ on the unknot. For a knot $K$ it is a polynomial in $v^{\pm2}$ and $z^2$, it does not depend on the orientation, and $P_K(1,z)$ is the Conway polynomial. Put
\[
 p_K(v)=P_K(v,0),\qquad m_k(K)=\Bigl(\frac{d}{dy}\Bigr)^{\!k}p_K(e^y)\Big|_{y=0},\qquad H_b(K)=\det\bigl(m_{i+j}(K)\bigr)_{i,j=0}^{b}.
\]
Substitute $v=e^{Nh/2}$ and $z=e^{h/2}-e^{-h/2}$. For every link $P_L$ is a polynomial in $v^{\pm1}$, $z$ and $(v^{-1}-v)/z$, so it becomes a power series in $h$ whose coefficients are polynomials in $N$. Since $P_{L_+}-P_{L_-}=vz\,P_{L_0}+(v^2-1)P_{L_-}$ and both $vz$ and $v^2-1$ are divisible by $h$, the coefficient of $h^k$ is an invariant of order at most $k$ for every $N$. This is the argument of Birman and Lin \cite{bl}. Hence the coefficient of $N^kh^k$ is of order at most $k$. For a knot it equals $m_k(K)/(2^kk!)$, because the other coefficients of $P_K$ as a polynomial in $z$ are multiplied by powers of $z$, which raise the degree in $h$ and not in $N$. So $m_k$ has order at most $k$, and $H_b$ is of finite type.

Let $K$ be the closure of a braid with $b$ strands. By the inequality of Morton \cite{morton} and of Franks and Williams \cite{fwil}, the powers of $v$ in $P_K$ lie in an interval of length $2(b-1)$. They are even. So $p_K(v)=\sum_{i=1}^bc_iv^{\lambda_i}$ and $m_k(K)=\sum_ic_i\lambda_i^k$. The matrix $(m_{i+j}(K))$ with $b+1$ rows is then a sum of $b$ matrices of rank one, and $H_b(K)=0$.

The invariant $H_b$ is not constant. It is zero on the unknot, where $m_0=1$ and $m_k=0$ for $k\ge1$. The polynomial is multiplicative for connected sums, and $p_T(v)=2v^2-v^4$ for one of the two trefoils. So $p_K(v)=(2v^2-v^4)^b$ for $K=T^{\#b}$. This is a sum of exactly $b+1$ powers $c_iv^{\lambda_i}$ with $c_i\ne0$ and different $\lambda_i$. Hence $H_b(K)=\prod_ic_i\prod_{i<j}(\lambda_i-\lambda_j)^2\ne0$.

\emph{Mirror images.} The polynomial of the mirror image of $K$ is $P_K(v^{-1},z)$. So $m_3$ changes its sign under reflection, and it vanishes on a knot that is equivalent to its mirror image, with either orientation. It is not constant, since $m_3(T)=16-64=-48$.

In each case Corollary~\ref{atoms}(a) applies.
\end{proof}

The same argument applies to every family of knots on which a polynomial in finitely many invariants of finite type vanishes, as long as this polynomial is not constant on knots. The corollary gives no rate of growth for the genus or the braid index. The method cannot show that the unknotting number tends to infinity. By a theorem of Ohyama, Taniyama and Yamada \cite{oty}, for every knot and every $m$ there is a knot with unknotting number one on which all invariants of finite type of order at most $m$ take the same values. We do not know whether the bridge number of $K_n$ tends to infinity.

\paragraph{A linear bound for the genus of petal knots.}
For petals there is a bound with a rate, which holds with positive probability and not with probability tending to one. Proposition~\ref{gridwrithe} below is its analogue for grids. Let $g_4(K)$ be the least genus of a smooth oriented surface in the four-ball with boundary $K$. It is at most the genus of $K$ and at most the unknotting number. For heights $\pi$ on the strands $0,\dots,2n$ let
\[
 w(\pi)=\sum_{0\le i<j\le2n}(-1)^{j-i}\,\sgn\bigl(\pi(j)-\pi(i)\bigr).
\]
Move the strands apart near the centre, so that every two of them cross once. Up to a sign that is the same for all $\pi$, the sum of the signs of these crossings is $w(\pi)$. This is the writhe of the petal diagram in \cite{ezw}. Even-Zohar proved there that for a uniformly random $\pi$ the quotient $w(\pi)/n$ converges in distribution to a variable $W$ with the characteristic function $\prod_{k\ge1}1/\cosh\frac{2t}{\pi k}$.

\begin{proposition}\label{bennequin}
Let $K$ be the knot of the petal diagram with $2n+1$ petals and heights $\pi$. Then
\[
 2g_4(K)\ \ge\ |w(\pi)|-n .
\]
Hence in the petal model, for every $\varepsilon>0$,
\begin{gather*}
 \liminf_{n\to\infty}\Pro\bigl(g_4(K_{2n+1})\ge\varepsilon n\bigr)\ \ge\ \Pro\bigl(|W|>1+2\varepsilon\bigr)>0,\\
 \liminf_{n\to\infty}\frac{\E\,g_4(K_{2n+1})}{n}\ \ge\ \tfrac12\,\E\bigl(|W|-1\bigr)^+>0 .
\end{gather*}
The same bounds hold for the genus and for the unknotting number of $K_{2n+1}$.
\end{proposition}
\begin{proof}
Move the strands a little, so that they become tangent to a small circle around the centre $o$ and pass $o$ on their left. This does not change the knot, since the strands have different heights. The direction of strand $i$ is $2\pi i(n+1)/(2n+1)$, so no two strands are parallel, and any two of them still cross exactly once. Along a strand the angle around $o$ grows by a little less than $\pi$. The petal after strand $i$ joins two neighbours among the $4n+2$ ends of the strands, and along the strand and this petal together the angle grows by $\pi+\pi/(2n+1)$. So the angle grows along the whole curve, by $2\pi(n+1)$ in total, and the diagram is a closed braid with $n+1$ strands. The sum of the exponents of this braid is the writhe. The strands $i<j$ cross with the orientation sign $(-1)^{j-i}$, as in Section~\ref{proof}, and the upper strand is the one with the larger height.

For a closed braid with $b$ strands and exponent sum $e$ whose closure is a knot $K$, Bennequin \cite{bennequin} proved that $|e|-b+1$ is at most twice the genus of $K$, and Rudolph \cite{rudolph} proved that it is at most $2g_4(K)$. With $b=n+1$ this is the first claim. By \cite{ezw} the variable $W$ is a sum of independent variables with positive densities on the line. So its law has no atoms and its support is the whole line. Hence $\Pro(|w(\pi)|-n\ge2\varepsilon n)$ tends to $\Pro(|W|\ge1+2\varepsilon)$, which is positive. The function $x\mapsto(|x|-1)^+$ is continuous and not negative, which gives the bound for the mean.
\end{proof}

A simulation of $W$ gives $\Pro(|W|>1)\approx0.20$ and $\frac12\E(|W|-1)^+\approx0.045$. In the other direction, the unknotting number of a knot with $2n+1$ petals is at most $n(n-1)/2$ \cite{acf}. So in the petal model with $n\ge2$ the mean of the unknotting number lies between a constant times $n$ and $n^2$. The closed braid above bounds the genus by $n^2$ and the braid index by $n+1$, and Proposition~\ref{gridgenus} and the remarks after it improve both bounds. The inequality is sharp. By \cite[Proposition~6]{ezw} and the text after it, the largest value of $|w|$ is $n^2$, and up to rotation it is attained only by the diagrams of the torus knot of type $(n,n+1)$ and of its mirror image. For them both sides are equal to $n^2-n$. The bound does not show that the genus grows linearly with probability tending to one, and it says nothing new about the crossing number.

\paragraph{An upper bound of order $n^{3/2}$ for the genus.}
The diagrams of the grid and petal models have of the order of $n^2$ crossings, and Seifert's algorithm bounds the genus by a number of this order. For random diagrams the genus is smaller. The first three inequalities of the next proposition are essentially known. The first bound is the genus of a Seifert surface built from the grid, see \cite{wy}, where the formula is taken from \cite[Section~3.4]{oss}. It also follows from the gradings of the generators of the grid complex, see \cite{itz}, where the minima of the rows and columns of the matrix $w$ are used as in the third inequality. The estimate for random diagrams is the new part. A \emph{grid diagram of size $N\ge2$} is a closed path of $N$ horizontal and $N$ vertical segments as in the grid model, with distinct coordinates $X_k$, distinct heights $Y_k$ and the vertical segments above.

\begin{proposition}\label{gridgenus}
Let $K$ be the knot of a grid diagram of size $N$. For $0\le i,j<N$ let $w(i,j)$ be the winding number of the diagram around a point $(x,y)$ such that exactly $i$ of the numbers $X_k$ are smaller than $x$ and exactly $j$ of the numbers $Y_k$ are smaller than $y$, and put $w(i,j)=0$ if $i=N$ or $j=N$. Let $\theta$ be the sum, over the $2N$ vertices of the path, of the mean of $w$ over the four points next to the vertex, one in each quadrant. Let $m^-$ and $m^+$ be the smallest and the largest value of $\sum_iw(i,\sigma(i))$ over the permutations $\sigma$ of $\{0,\dots,N-1\}$. Then the genus $g(K)$ satisfies
\begin{align*}
 2g(K)+N-1\ &\le\ \min\bigl\{\theta-2m^-,\ 2m^+-\theta\bigr\}\ \le\ m^+-m^-\\
 &\le\ \sum_{i}\Bigl(\max_jw(i,j)-\min_jw(i,j)\Bigr)\ \le\ \Bigl\lfloor\frac{N^2}4\Bigr\rfloor .
\end{align*}
A knot with a petal diagram with $N=2n+1\ge3$ petals, or its mirror image, has a grid diagram of size $N$ in which the heights $Y_k$ are the heights of the strands. In the grid model and in the petal model
\[
 \E\,g(K_n)\le3n^{3/2}\qquad\text{and}\qquad\E\,g(K_{2n+1})\le3(2n+1)^{3/2}.
\]
\end{proposition}
\begin{proof}
Manolescu, Ozsv\'ath and Sarkar \cite{mos} attach to a grid diagram a complex with one generator for each permutation $\sigma$. Its Alexander grading is $\frac12\theta-\frac12(N-1)-\sum_iw(i,\sigma(i))$ \cite[equation~(2)]{mos}. The homology of the complex is $\widehat{HFK}(K)\otimes V^{\otimes(N-1)}$, where $\widehat{HFK}(K)$ is the knot Floer homology of $K$ and $V$ has one generator of Alexander grading $0$ and one of Alexander grading $-1$ \cite[Theorem~1.1]{mos}. The complex and its homology have coefficients in $\Z/2$. The largest Alexander grading in which $\widehat{HFK}(K)$ is not zero is $g(K)$ \cite{osgenus}, also with these coefficients \cite[Theorem~1.3.2]{oss}, and the smallest is $-g(K)$, because the groups are symmetric \cite{osknot}, \cite[Section~7.1]{oss}. So the homology is not zero in the gradings $g(K)$ and $-g(K)-(N-1)$, and the complex has generators with these two gradings. Hence $g(K)\le\frac12\theta-\frac12(N-1)-m^-$ and $-g(K)-(N-1)\ge\frac12\theta-\frac12(N-1)-m^+$. These are the two bounds in the first inequality. Their mean is $m^+-m^-$, which gives the second inequality. The third one holds because every sum $\sum_iw(i,\sigma(i))$ lies between $\sum_i\min_jw(i,j)$ and $\sum_i\max_jw(i,j)$.

That a petal diagram gives a grid diagram of the same size is well known, see \cite[Lemma~2.2]{leelee}. We give the argument, because we need the heights. A diagram with one petal gives the trivial knot, so let $n\ge1$. For a petal diagram with $N=2n+1$ petals, cut the knot at the $N$ points where it meets the vertical axis through the centre. The piece between the strands $i$ and $i+1$ consists of half of strand $i$, a petal and half of strand $i+1$. By the directions in the proof of Proposition~\ref{bennequin}, it leaves the axis in the direction $\theta_i=2\pi i(n+1)/N$ and comes back from the direction $\theta_i+\pi/N$. Modulo $2\pi$ the interval $[\theta_i,\theta_i+\pi/N]$ is $[\pi i/N,\pi(i+1)/N]$ for even $i$ and $[\pi+\pi i/N,\pi+\pi(i+1)/N]$ for odd $i$. These $N$ intervals of directions are disjoint. So each piece can be pushed, inside its own sector, into a vertical half-plane bounded by the axis. The knot becomes a union of $N$ arcs in $N$ half-planes, and the arc $i$ joins the points of the axis at the heights of the strands $i$ and $i+1$. Such an arc presentation gives a grid diagram of size $N$ of the knot or of its mirror image \cite{cromwell}: the arcs become the vertical segments, in the order of their half-planes around the axis, and the points on the axis become the horizontal segments. A knot and its mirror image have the same genus.

For the last two claims, note that a ray that goes down from a point $(x,y)$ meets the horizontal segments with $Y_k<y$ for which $x$ lies between $X_k$ and $X_{k+1}$. So, up to a sign that is the same for all points, the winding number around $(x,y)$ is
\[
 \sum_{k:\,Y_k<y}d_k,\qquad d_k=\varepsilon(X_k)-\varepsilon(X_{k+1}),
\]
where $\varepsilon(u)=1$ for $u<x$ and $\varepsilon(u)=0$ for $u>x$. The numbers $d_k\in\{-1,0,1\}$ have the sum zero. As $y$ grows, they enter the sum in the order of the heights. If $d_k\ne0$, exactly one end of the $k$th horizontal segment lies on the left of $x$. Each of the $i$ numbers $X_k<x$ belongs to two horizontal segments, and so does each of the other $N-i$. So at most $\min(i,N-i)$ of the $d_k$ are equal to $1$, and equally many to $-1$. Two values of $w(i,\cdot)$ differ by a sum of some of the $d_k$, so $\max_jw(i,j)-\min_jw(i,j)\le\min(i,N-i)$. The sum of these numbers over $i$ is $\lfloor N^2/4\rfloor$. This is the last inequality.

Now let the order of the heights $Y_k$ be uniformly random and independent of the $X_k$, as it is in both models. For a fixed $i$ the numbers $w(i,0),\dots,w(i,N-1)$ are, up to the sign, $S_0,\dots,S_{N-1}$, where $S_m$ is the sum of the first $m$ of the numbers $d_k$ in a uniformly random order. After $m$ steps the mean of the remaining numbers is $-S_m/(N-m)$. Hence $S_m/(N-m)$, $0\le m<N$, is a martingale, and
$\E S_m^2=\frac{m(N-m)}{N(N-1)}\sum_kd_k^2\le\frac{m(N-m)}{N-1}$. Let $m_0=\lfloor N/2\rfloor$. By Doob's inequality
\[
 \E\max_{m\le m_0}S_m^2\ \le\ N^2\,\E\max_{m\le m_0}\frac{S_m^2}{(N-m)^2}\ \le\ \frac{4N^2\,\E S_{m_0}^2}{(N-m_0)^2}\ \le\ \frac{4N^2m_0}{(N-1)(N-m_0)}\ \le\ \frac{4N^2}{N-1}.
\]
For $m>m_0$ the number $-S_m$ is the sum of the last $N-m\le m_0$ numbers, and the reversed order is also uniform. So $\E\max_mS_m^2\le8N^2/(N-1)$, and the mean of $\max_jw(i,j)-\min_jw(i,j)\le2\max_m|S_m|$ is at most $2\sqrt8\,N/\sqrt{N-1}$. For $i=0$ all $d_k$ vanish. The other $N-1$ values of $i$ give $\E\,2g(K)\le2\sqrt8\,N\sqrt{N-1}\le6N^{3/2}$.
\end{proof}

For a diagram with $2n+1$ petals of the torus knot of type $(n,n+1)$ both ends of the chain in Proposition~\ref{gridgenus} are $n^2+n$, so all its inequalities are equalities. The program confirms this for the heights $ni$ modulo $2n+1$ and $2\le n\le7$. In general the bound $\lfloor N^2/4\rfloor$ shows that a knot with a grid diagram of size $N$ has genus at most $(N-2)^2/8$, and that a knot with a diagram with $2n+1$ petals has genus at most $n(n-1)/2$. For $n\ge1$ its braid index is at most $n$, because the braid index of a knot is at most half the size of a grid diagram, compare \cite{cromwell,nt}. Indeed, close the horizontal lines of the diagram to circles behind it. Each circle bounds a disc that meets the knot only in the horizontal segment on this circle, since the horizontal segments lie below the vertical ones. Replace every horizontal segment that runs to the left by the rest of its circle. Then the curve turns around an axis behind the diagram in one direction only, once for each replaced segment. The same can be done with the segments that run to the right, and one of the two numbers of segments is at most $N/2$.

The two extreme values $m^\pm$ are solutions of assignment problems \cite{wy}. From below, $2g(K)$ is at least the breadth of the Alexander polynomial, the difference of its largest and its smallest exponent. Up to a sign and a power of $t$, the product of this polynomial with $(1-t)^{N-1}$ is the determinant of the matrix with the entries $t^{w(i,j)}$ \cite[Section~3.3]{oss}. We computed these numbers for random diagrams. The table gives the means of the breadth, of the first bound $\min\{\theta-2m^-,2m^+-\theta\}-(N-1)$ for $2g$ and of the column bound $\sum_i(\max_jw(i,j)-\min_jw(i,j))-(N-1)$ for $2g$, divided by $N^{3/2}$, with their standard errors. The breadth was computed for the given number of diagrams, the bounds for $400$ diagrams of each size.
\begin{center}
\small
\begin{tabular}{lccccc}
model & $N$ & diagrams & breadth & first bound & column bound\\\hline
grid & $50$ & $100$ & $0.075\pm0.002$ & $0.202\pm0.002$ & $0.439\pm0.005$\\
grid & $100$ & $100$ & $0.095\pm0.001$ & $0.261\pm0.002$ & $0.514\pm0.004$\\
grid & $200$ & $40$ & $0.107\pm0.002$ & $0.295\pm0.002$ & $0.562\pm0.005$\\
grid & $400$ & $8$ & $0.117\pm0.005$ & $0.322\pm0.002$ & $0.596\pm0.004$\\
petal & $51$ & $100$ & $0.142\pm0.004$ & $0.277\pm0.003$ & $0.579\pm0.006$\\
petal & $101$ & $100$ & $0.165\pm0.003$ & $0.326\pm0.003$ & $0.651\pm0.006$\\
petal & $201$ & $40$ & $0.174\pm0.004$ & $0.362\pm0.003$ & $0.693\pm0.006$\\
\end{tabular}
\end{center}
In all eight grids of size $400$ the breadth is larger than $2N$. The table suggests that the genus grows faster than linearly, and it is compatible with the order $N^{3/2}$ of the bound. We cannot prove this. The numbers $\max_jw(i,j)-\min_jw(i,j)$ in the column bound are ranges of random walks that return to zero. In the walk of column $i$ about $2i(N-i)/N$ steps are not zero for grids, and about $2\min(i,N-i)$ for petals. If the walks are replaced by Brownian bridges with these variances, whose ranges have the mean $\sqrt{\pi/2}$ times the standard deviation, the column bound for $2g$ becomes $\frac18\pi^{3/2}N^{3/2}\approx0.70\,N^{3/2}$ for grids and $\frac13\sqrt{2\pi}\,N^{3/2}\approx0.84\,N^{3/2}$ for petals. We have not written out this limit.

\paragraph{The writhe of a grid diagram and a linear bound for grid knots.}
For grids the argument of Proposition~\ref{bennequin} needs the law of the writhe of the diagram. Let $G$ be a grid diagram of size $n$ with coordinates $X_k$ and heights $Y_k$ in $[0,1)$, which is no restriction, since only their order matters. Put $X_{n+1}=X_1$ and $Y_{n+1}=Y_1$, and let $w(G)$ be its writhe, the sum of the signs of its crossings. Each of the $2n$ corners of $G$ is an end of a horizontal and of a vertical segment. Let $B$ be the number of corners from which these two segments leave to the right and downwards, or to the left and upwards. Let $A=2n-B$ and
\[
 \hat w(G)=w(G)+\tfrac14(A-B),\qquad A_{kl}=\sum_{j=1}^n\bigl(e_k(X_{j+1})-e_k(X_j)\bigr)\,e_{-l}(Y_j),\qquad e_k(x)=e^{2\pi ikx}.
\]
Doig \cite{doig} observed that the writhe of a random grid diagram of size $n$ has a symmetric law, since a reflection preserves the model and changes all crossings, so its odd moments vanish. From simulations Doig conjectured the variance $n^2/18$ and the kurtosis $3.5$ \cite[Conjecture~8]{doig}.

\begin{proposition}\label{gridwrithe}
\begin{enumerate}
\item[(a)] If $G$ is a grid diagram of size $n$ of a knot $K$, then $2g_4(K)\ge1+|\hat w(G)|-\frac n2$.
\item[(b)] For every grid diagram of size $n$,
\[
 \hat w(G)=-\frac1{4\pi^2}\lim_{M\to\infty}\sum_{0<|k|,|l|\le M}\frac{|A_{kl}|^2}{kl}.
\]
\item[(c)] In the grid model all odd moments of $w(G)$ vanish, and its variance is $n(4n-5)/72$ for $n\ge4$. The quotients $w(G)/n$ and $\hat w(G)/n$ converge in distribution, with all moments, to
\[
 \widehat W=\frac1{\pi^2}\sum_{k,l\ge1}\frac{E_{kl}-E'_{kl}}{kl},
\]
where the variables $E_{kl}$ and $E'_{kl}$ are independent and exponential with mean one, and the series converges in $L^2$. The characteristic function of $\widehat W$ is $\prod_{l\ge1}z_l/\sinh z_l$ with $z_l=t/(\pi l)$. Its variance is $\frac1{18}$ and its kurtosis is $\frac{87}{25}$.
\item[(d)] In the grid model, for every $\varepsilon>0$,
\begin{gather*}
 \liminf_{n\to\infty}\Pro\bigl(g_4(K_n)\ge\varepsilon n\bigr)\ \ge\ \Pro\bigl(|\widehat W|>\tfrac12+2\varepsilon\bigr)>0,\\
 \liminf_{n\to\infty}\frac{\E\,g_4(K_n)}{n}\ \ge\ \tfrac12\,\E\bigl(|\widehat W|-\tfrac12\bigr)^+>0 .
\end{gather*}
The same bounds hold for the genus and for the unknotting number of $K_n$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) This is the slice Bennequin inequality for the two Legendrian knots of a grid diagram, for which see \cite{ng} and \cite{nt}. Turn $G$ by $45$ degrees counterclockwise. Then the horizontal segments have the slope $1$ and the vertical ones the slope $-1$, so at every crossing the segment with the smaller slope is above. The corners counted by $B$ are the points of the curve where the first coordinate has a local extremum. Replace them by cusps and round the other corners. The result is the front of a Legendrian knot of the type of $K$ for the standard contact structure $dz=y\,dx$, drawn in the plane of $x$ and $z$ and seen from the side of negative $y$, where the strand with the smaller slope $y$ is nearer. It has the crossings of $G$ and $B$ cusps. Its Thurston--Bennequin number is the writhe of the front minus half the number of cusps \cite{etnyre}, that is $w(G)-\frac12B$, and by a theorem of Rudolph \cite{rudolphtb} it is at most $2g_4(K)-1$. If $G$ is turned clockwise and all crossings are changed, the same construction gives a front of the mirror image of $K$ with the writhe $-w(G)$ and $A$ cusps. The mirror image has the same $g_4$. Since $A+B=2n$, the two inequalities are $2g_4(K)-1\ge\pm\hat w(G)-\frac n2$.

(b) Let $s(x)=\frac12-\{x\}$ if $x$ is not an integer, where $\{x\}$ is the fractional part, and $s(x)=0$ if $x$ is an integer. For different $a,c\in[0,1)$ the indicator of $a<c$ is $s(c-a)+c-a+\frac12$. The vertical segment $i$ lies at $X_{i+1}$ and runs from $Y_i$ to $Y_{i+1}$. The horizontal segment $j$ lies at the height $Y_j$ and runs from $X_j$ to $X_{j+1}$. For $j\ne i,i+1$ they cross if $X_{i+1}$ lies between $X_j$ and $X_{j+1}$ and $Y_j$ between $Y_i$ and $Y_{i+1}$, and the sign of the crossing is then $-\sgn(X_{j+1}-X_j)\,\sgn(Y_{i+1}-Y_i)$. So $w(G)=-\sum_{j\ne i,i+1}u_{ij}v_{ij}$ with
\[
 u_{ij}=1_{X_j<X_{i+1}}-1_{X_{j+1}<X_{i+1}}=f_{ij}+X_{j+1}-X_j,\qquad v_{ij}=1_{Y_i<Y_j}-1_{Y_{i+1}<Y_j}=g_{ij}+Y_{i+1}-Y_i,
\]
\[
 f_{ij}=s(X_{i+1}-X_j)-s(X_{i+1}-X_{j+1}),\qquad g_{ij}=s(Y_j-Y_i)-s(Y_j-Y_{i+1}).
\]
For $j=i$ and $j=i+1$ define $u_{ij}=f_{ij}+X_{j+1}-X_j$ and $v_{ij}=g_{ij}+Y_{i+1}-Y_i$. Then $u_{ii}v_{ii}=\frac14\sgn(X_{i+1}-X_i)\sgn(Y_{i+1}-Y_i)$, which is $\frac14$ if the corner $(X_{i+1},Y_i)$ is counted by $B$ and $-\frac14$ if not, and $u_{i,i+1}v_{i,i+1}=\frac14\sgn(X_{i+2}-X_{i+1})\sgn(Y_{i+1}-Y_i)$ is the same for the corner $(X_{i+1},Y_{i+1})$. So $\hat w(G)=-\sum_{i,j}u_{ij}v_{ij}$, where the sum now runs over all $i$ and $j$. For every $i$ the sums over $j$ of $f_{ij}$ and of $X_{j+1}-X_j$ vanish, and for every $j$ the sums over $i$ of $g_{ij}$ and of $Y_{i+1}-Y_i$ vanish. Hence
\[
 \hat w(G)=-T(s,s),\qquad T(f,g)=\sum_{i,j}\bigl(f(X_{i+1}-X_j)-f(X_{i+1}-X_{j+1})\bigr)\bigl(g(Y_j-Y_i)-g(Y_j-Y_{i+1})\bigr).
\]
The partial sums $s_M(x)=\sum_{0<|k|\le M}e_k(x)/(2\pi ik)$ of the Fourier series of $s$ converge to $s(x)$ at every point. So $T(s_M,s_M)$ tends to $T(s,s)$, and
\begin{multline*}
 T(s_M,s_M)=\sum_{0<|k|,|l|\le M}\frac{-1}{4\pi^2kl}\Bigl(\sum_ie_k(X_{i+1})\bigl(e_{-l}(Y_i)-e_{-l}(Y_{i+1})\bigr)\Bigr)\\
 \cdot\Bigl(\sum_j\bigl(e_{-k}(X_j)-e_{-k}(X_{j+1})\bigr)e_l(Y_j)\Bigr).
\end{multline*}
The first sum in brackets is $A_{kl}$ and the second is $-\overline{A_{kl}}$.

(c) The reflection of the heights preserves the model and changes the sign of $w$, so the odd moments vanish.

Now let the $X_k$ and $Y_k$ be independent and uniform on $[0,1)$. Their order is that of the grid model, and $w$, $A$ and $B$ depend only on the order. For the variance take the indices modulo $n\ge4$ and put $\psi_{ij}=f_{ij}g_{ij}$, $S=\sum_{j\ne i,i+1}\psi_{ij}$ and $R=w+S$. By the proof of (b), $R$ is the sum of $u_{ij}v_{ij}-\psi_{ij}$ over the $2n$ pairs with $j=i$ or $j=i+1$. Translate all $X_k$ by $t$ and all $Y_k$ by $t'$ modulo one. This preserves the law and all $f_{ij}$ and $g_{ij}$, and the averages of $X_{j+1}-X_j$ over $t$ and of $Y_{i+1}-Y_i$ over $t'$ vanish. So the average of $R$ over $t$ and $t'$ is zero, $\E RS=0$ and $\E w^2=\E S^2+\E R^2$.

The mean of $s(X_a-X_b)\,s(X_c-X_d)$ with $a\ne b$ and $c\ne d$ is $\pm\frac1{12}$ if $\{a,b\}=\{c,d\}$ and zero otherwise. The pairs of indices in $f_{ij}$ are $\{i+1,j\}$ and $\{i+1,j+1\}$, those in $g_{ij}$ are $\{i,j\}$ and $\{i+1,j\}$. So $\E\psi_{ij}^2=\frac16\cdot\frac16$ for $j\ne i,i+1$, and another term $\psi_{i'j'}$ of $S$ has a pair in common with $\psi_{ij}$ in both factors only if $i'\in\{j-1,j\}$ and $j'\in\{i,i+1\}$. For each of these four the mean of the product is $\frac1{144}$, since the two factors have the same sign. The term $(j-1,i+1)$ is missing in $S$ if $j=i+2$, and the term $(j,i)$ is missing if $j=i-1$. Hence
\[
 \E S^2=\frac{n(n-2)}{36}+\frac{4n(n-2)-2n}{144}=\frac{n(4n-9)}{72}.
\]
For $R$ put $p_i=\frac12\sgn(X_{i+1}-X_i)$ and $\sigma_i=s(X_{i+1}-X_i)$. Then $\E p_ip_k$ is $\frac14$ for $k=i$, $-\frac1{12}$ for $k=i\pm1$ and zero otherwise, and $\E\sigma_i\sigma_k=\E p_i\sigma_k$ is $\frac1{12}$ for $k=i$ and zero otherwise. The same holds for the numbers $q_i=\frac12\sgn(Y_{i+1}-Y_i)$ and $\tau_i=s(Y_{i+1}-Y_i)$ of the heights. The term of $R$ at the corner $(X_{i+1},Y_i)$ is $p_iq_i-\sigma_i\tau_i$, and the term at the corner $(X_{i+1},Y_{i+1})$ is $p_{i+1}q_i-\sigma_{i+1}\tau_i$. So the product of the term of $R$ at a corner with itself has the mean $\frac1{16}-\frac1{144}$, with the terms at the two neighbouring corners $-\frac1{48}$ each, with those at the two next corners $\frac1{144}$ each, and with all others zero. The sum of these means is $\frac1{36}$, so $\E R^2=\frac n{18}$ and $\E w^2=\frac{n(4n-9)}{72}+\frac n{18}=\frac{n(4n-5)}{72}$.

Let $f$ and $g$ be bounded odd functions of period one. We claim that, with an absolute constant $C$,
\begin{equation}\label{bilinear}
 \E\,T(f,g)^2\le C\bigl(n^2\|f\|_2^2\|g\|_2^2+n\|f\|_\infty^2\|g\|_\infty^2\bigr).
\end{equation}
Write $\phi_{ij}$ for the term of $T(f,g)$ with the indices $i,j$. For $j\ne i,i+1$ it is a function of six different variables, its mean over $X_{i+1}$ vanishes, and so does its mean over $Y_j$. So $\E\phi_{ij}\phi_{i'j'}=0$ unless $i+1\in\{i'+1,j',j'+1\}$ and $j\in\{j',i',i'+1\}$. Since $j\ne i,i+1$, this leaves $(i',j')=(i,j)$ and the four pairs with $i'\in\{j-1,j\}$ and $j'\in\{i,i+1\}$, and for each of them $|\E\phi_{ij}\phi_{i'j'}|\le16\|f\|_2^2\|g\|_2^2$ by the Cauchy--Schwarz inequality. The $2n$ terms with $j=i$ or $j=i+1$ are $-f(X_{i+1}-X_i)\,g(Y_i-Y_{i+1})$ and $-f(X_{i+1}-X_{i+2})\,g(Y_{i+1}-Y_i)$, because $f(0)=g(0)=0$. They have mean zero, they are bounded by $\|f\|_\infty\|g\|_\infty$, and two of them are independent if their indices differ by more than two. This proves \eqref{bilinear}. The same argument bounds the moments of $T(s,s)$. Here $|\phi_{ij}|\le1$. The mean of a product of $2r$ terms with $j\ne i,i+1$ vanishes unless each of its $4r$ indices differs by at most one from an index of another term of the product. Then the indices form at most $2r$ groups of neighbouring numbers, so there are at most $C_rn^{2r}$ such products. The other $2n$ terms are bounded by one. Hence $\E\,T(s,s)^{2r}\le C_rn^{2r}$, and all moments of $\hat w/n$ are bounded.

Fix $M$. For $l\ne0$ the terms of $A_{kl}$ with $j<n$ are bounded martingale differences for the $\sigma$-fields generated by $X_1,\dots,X_{j+1},Y_1,\dots,Y_j$, and the last term is bounded. Given the earlier variables, the covariance of the terms with the index $j$ of $A_{kl}$ and $A_{k'l'}$ is $\delta_{ll'}(\delta_{kk'}+e_{k-k'}(X_j))$, and for $m\ne0$ the average of $e_m(X_j)$ over $j$ tends to zero. By the martingale central limit theorem, as in the proof of Proposition~\ref{limit}, the numbers $n^{-1/2}A_{kl}$ with $0<|k|,|l|\le M$ converge jointly in distribution to centred complex normal variables $Z_{kl}$ with $Z_{-k,-l}=\overline{Z_{kl}}$, $\E Z_{kl}\overline{Z_{k'l'}}=2\delta_{kk'}\delta_{ll'}$ and $\E Z_{kl}Z_{k'l'}=0$ for $k,k'\ge1$. The last formula is the one before it with $-k',-l'$ in place of $k',l'$, since $k\ne-k'$. So the variables $\frac12|Z_{kl}|^2$ with $k\ge1$ are independent and exponential with mean one, and by (b) for $s_M$ the quotient $-T(s_M,s_M)/n$ converges in distribution to the partial sum $\widehat W_M$ of the series for $\widehat W$ over $k,l\le M$, whose law is symmetric. The functions $s_M$ are bounded uniformly in $M$, and $\|s-s_M\|_2^2\le1/M$. Since $T(s,s)-T(s_M,s_M)=T(s-s_M,s)+T(s_M,s-s_M)$, the bound \eqref{bilinear} gives $\E(T(s,s)-T(s_M,s_M))^2\le C(n^2/M+n)$. Also $\widehat W_M\to\widehat W$ in $L^2$. So $\hat w/n$ converges in distribution to $\widehat W$ \cite[Theorem~3.2]{billingsley}, and the moments converge because they are bounded. The number $A-B$ is a sum of $2n$ signs with mean zero, one for each corner, and two of them are independent if the indices of their corners differ by more than two. So $(A-B)/n\to0$ in $L^2$, it is bounded by $2$, and $w/n$ has the same limit.

The variable $(E_{kl}-E'_{kl})/a$ has the characteristic function $1/(1+t^2/a^2)$. With the product formula $\sinh z=z\prod_{k\ge1}(1+z^2/\pi^2k^2)$ this gives the characteristic function of $\widehat W$. Its variance is the sum of the numbers $2/(\pi^4k^2l^2)$, which is $\frac1{18}$. Its fourth cumulant is the sum of the numbers $12/(\pi^8k^4l^4)$, which is $\frac1{675}$. So the kurtosis is $3+\frac{324}{675}$.

(d) By (a), $2g_4(K_n)\ge(|\hat w|-\frac n2)^+$, and $2g_4(K_n)>2\varepsilon n$ if $|\hat w|/n>\frac12+2\varepsilon$. The set of all $x$ with $|x|>\frac12+2\varepsilon$ is open, and $x\mapsto(|x|-\frac12)^+$ is continuous and not negative, so both bounds follow from (c). The probability is positive, because $\widehat W$ is the sum of $(E_{11}-E'_{11})/\pi^2$, which has a positive density on the line, and an independent variable.
\end{proof}

Numerically $\Pro(|\widehat W|>\frac12)\approx0.0375$ and $\frac12\E(|\widehat W|-\frac12)^+\approx0.0020$. So in the grid model too the means of the genus, of $g_4$ and of the unknotting number grow at least linearly, with a small constant. The inequality in (a) is an equality for the grid diagrams of size $2r+1$ of the torus knots of type $(r,r+1)$ with $2\le r\le7$ used above. By the proof of (a) the Thurston--Bennequin numbers of the two Legendrian knots of $G$ are $\hat w(G)-\frac n2$ and $-\hat w(G)-\frac n2$. Their sum is $-n$, see \cite{ng}. So by (c) the Thurston--Bennequin number of the Legendrian knot of a random grid diagram, divided by $n$, converges in distribution to $\widehat W-\frac12$.

Part (c) answers the conjecture of Doig. The variance is $\frac1{18}n^2-\frac5{72}n$, so it is not $n^2/18$, which is its leading term. The kurtosis tends to $\frac{87}{25}=3.48$ and not to $3.5$.

The law of $\widehat W$ is known from other statistics. It is the limit law, for independent angles, of the circular rank correlation of Fisher and Lee \cite{fl} in the normalization of \cite[Section~3.4]{ezw}, and of $n^{-2}$ times the sum of the signs of all triples in a random permutation, for which Janson, Nakamura and Zeilberger \cite[Remark~4.7]{jnz} give the generating function $\prod_{m\ge1}\frac{t/(m\pi)}{\sin(t/(m\pi))}$. New here is that it is the limit law of the writhe of a random grid diagram. Since $\sum_k(E_{kl}-E'_{kl})/k$ has the logistic law, $\widehat W$ is also the sum of the series $\pi^{-2}\sum_{l\ge1}\Lambda_l/l$ with independent variables $\Lambda_l$ that have the density $1/(4\cosh^2(x/2))$.

\paragraph{The linking number of a random grid link.}
The same computation gives the limit law in the grid model of links of Barthel and Kotorii \cite{bk}. Take $2n$ coordinates $X_1,\dots,X_{2n}$ and $2n$ heights $Y_1,\dots,Y_{2n}$, all independent and uniform on $[0,1)$. Only their orders matter, and these are independent and uniform. The first component of the link is the grid diagram of size $n$ with the coordinates $X_1,\dots,X_n$ and the heights $Y_1,\dots,Y_n$, the second is the one with the other $n$ coordinates and heights, and all vertical segments lie above. Barthel and Kotorii proved that the linking number $\lk$ of the two components, divided by $n$, converges in distribution to a law that is determined by its moments, and that the limit of the second moment is $\frac1{36}$. Let $A^1_{kl}$ and $A^2_{kl}$ be the sums $A_{kl}$ of the two components. Segments of different components have no common end. So the proof of (b), now without terms at corners, shows that the sum of the signs of the crossings of the vertical segments of the first component with the horizontal segments of the second is $-\lim_M\sum A^1_{kl}\overline{A^2_{kl}}/(4\pi^2kl)$. The same holds with the two components exchanged, and $\lk$ is half the sum of the signs of all crossings between the components. Hence
\[
 \lk=-\frac1{4\pi^2}\lim_{M\to\infty}\sum_{0<|k|,|l|\le M}\frac{\operatorname{Re}\bigl(A^1_{kl}\overline{A^2_{kl}}\bigr)}{kl}.
\]
The sums $A^1_{kl}$ and $A^2_{kl}$ depend on disjoint sets of variables. So the limits $Z^1_{kl}$ and $Z^2_{kl}$ of $n^{-1/2}A^1_{kl}$ and $n^{-1/2}A^2_{kl}$ are independent, and $\operatorname{Re}(Z^1_{kl}\overline{Z^2_{kl}})=\frac14|Z^1_{kl}+Z^2_{kl}|^2-\frac14|Z^1_{kl}-Z^2_{kl}|^2$ is a difference of two independent exponential variables with mean one. The bounds in the proof of (c) hold here too, and every term now has six different variables. So $\lk/n$ converges in distribution, with all moments, to $\frac12(\widehat W-\widehat W')$, where $\widehat W'$ is an independent copy of $\widehat W$. The characteristic function of the limit is $\prod_{l\ge1}(z_l/\sinh z_l)^2$ with $z_l=t/(2\pi l)$, its variance is $\frac1{36}$ and its kurtosis is $\frac{81}{25}$.

Corollary~\ref{generic} and Propositions~\ref{bennequin} and~\ref{gridwrithe} are the only lower bounds that we can prove for the genus of the random knot $K_n$, and Proposition~\ref{gridgenus} is the only upper bound of a smaller order than $n^2$. The crossing number of a knot is at least twice its genus. So a proof that the mean genus is at least a constant times $n^{3/2}$ would also prove, in a stronger form, the conjecture of \cite[Section~5.4]{survey} that the mean crossing number grows faster than linearly. Both questions remain open.

\sect{Checks and provenance}\label{checks}

\paragraph{Computer checks.}
The programs test single steps of the proofs and the final formulas for the Casson invariant $v_2$. In each model random curves were cut into the loops of Section~\ref{models}, and the curve with all loops has the same $v_2$ as the original curve. In $1000$ random products of triangles, also with common vertices, $v_2$ did not change with the parameters $t_k,t_k',s_k$ of Section~\ref{models}. For one product of two triangles it is $0$ for the direction $\mathbf u$ and $1$ for $-\mathbf u$. In random samples $\Phi$ vanishes on five and on six loops, $\Phi(c_1\otimes\cdots\otimes c_4)=\lk(c_1,c_3)\lk(c_2,c_4)$, and Lemma~\ref{reverse} holds. The formula for the linking number of two rectangles holds in $3000$ samples. For all crossing numbers from $3$ to $12$, the words in $\sigma_1,\sigma_2^{-1}$ and the even continued fractions give the same distribution of $v_2$.

Two predictions were tested with programs that compute the Conway polynomial from determinants. The average of $a_4$ over all petal diagrams with $5$, $7$ and $9$ petals fixes the polynomial after Proposition~\ref{polynomial}. The average for $11$ petals is $\frac{23}{48}$, the value of this polynomial at $n=5$. Its leading coefficient $\frac7{5760}$ is the value of \eqref{meanformula}. For closed $3$-braids that are knots, Theorem~\ref{braids} predicts $\E a_4/\ell^2\to\frac1{128}=0.0078125$. The Burau representation gives $0.00767$, $0.00774$ and $0.00778$ for $\ell=400$, $800$ and $1600$.

The table after \eqref{moments} is computed in exact arithmetic with Proposition~\ref{spectrum}.

For Proposition~\ref{links} pairs of random triangles were sampled. They are linked with probability $0.1524$ for vertices uniform in a cube, $0.1761$ on a sphere and $0.1452$ for normally distributed vertices, with standard errors below $0.0001$. For the sphere the exact value is $p=\frac1{10}+\frac3{4\pi^2}=0.17599\ldots$ Indeed the formula for $\E\,v_2(K_n)$ after Proposition~\ref{links} gives $\frac p{12}-\frac1{120}$ for $n=6$. A polygon with six edges is trivial or a trefoil, so this is the probability $\frac1{16\pi^2}$ of \cite{gps}. Hence $\E\,v_2(K_n)/n^2\to\frac p{72}=\frac1{720}+\frac1{96\pi^2}$ on the sphere. For the cube the predicted limit of $\E\,v_2(K_n)/n^2$ is about $0.002117$. The quadratic through the simulated means of $v_2(K_n)$ for $n=8$, $16$ and $32$ has the leading coefficient $0.00213\pm0.00002$.

The next table compares simulations with the limit laws of $v_2$. The entries are values of the
characteristic function at $u$.
\begin{center}
\small
\begin{tabular}{lcccc}
model & $u$ & simulation & limit & standard errors\\\hline
two-bridge, $c=2000$ & $1$ & $0.893+0.134i$ & $0.895+0.132i$ & $0.002,\ 0.003$\\
two-bridge, $c=2000$ & $3$ & $0.525+0.137i$ & $0.532+0.135i$ & $0.004,\ 0.004$\\
closed $3$-braids, $\ell=300$ & $6$ & $0.597+0.431i$ & $0.607+0.437i$ & $0.007,\ 0.006$\\
closed $3$-braids, $\ell=300$ & $12$ & $0.265+0.339i$ & $0.262+0.357i$ & $0.009,\ 0.008$\\
closed $4$-braids, $\ell=301$ & $6$ & $0.611+0.475i$ & $0.604+0.475i$ & $0.008,\ 0.007$\\
closed $4$-braids, $\ell=301$ & $12$ & $0.200+0.407i$ & $0.203+0.396i$ & $0.011,\ 0.009$\\
\end{tabular}
\end{center}
The samples have $20000$, $6000$ and $4000$ knots. The mean of $a_2$ over all two-bridge knots with
$c$ crossings, mirror images counted separately, computed exactly from the sequences $b$ up to reversal, differs from the expression of Cohen and Ville by $4.0\cdot10^{-5}$ for $c=39$ and by $1.2\cdot10^{-10}$ for $c=40$. For $c=159$ and $160$ the difference is below $10^{-21}$.

The table in Section~\ref{genus} was computed modulo the prime $998244353$. A coefficient that is not zero modulo this prime is not zero, so the breadths in the table are lower bounds for the true breadths. In every sample the breadth is at most the first bound of Proposition~\ref{gridgenus}, which tests the constant $\theta$. No program here computes a genus. For $120$ small diagrams the same program compares the second Conway coefficient of the polynomial with the Casson invariant computed from the crossings. This tests the determinant formula and the grid diagram of a petal diagram. The program also confirms the equalities for the torus knots.

For Proposition~\ref{gridwrithe} a program checks the identity $\hat w=-T(s,s)$ in $2000$ random grid diagrams of sizes $3$ to $40$, and the formula for $T(s_M,s_M)$ with $M=5$ in $100$ diagrams. In $1500$ random diagrams of sizes $4$ to $60$ the number $1+|\hat w|-\frac n2$ is at most the first bound for $2g$ of Proposition~\ref{gridgenus}, with equality in $37$ of them. The variance $n(4n-5)/72$ was also found by enumeration of all diagrams for $4\le n\le7$ and by an exact sum over pairs of crossings for $4\le n\le30$. The two numbers after the proposition come from a numerical inversion of the characteristic function. In $4000$ random grid diagrams of size $400$ the fraction with $|w|>\frac n2$ is $0.037\pm0.003$. The formula for the linking number of a grid link was checked in $300$ random links, and in $20000$ random links with $n=100$ the variance of $\lk/n$ times $36$ is $1.006$ and the kurtosis is $3.27$.

\paragraph{Provenance.}
Mohan Kolli asked for a paper with a wider scope than \cite{companion} and for uses of the result. Claude Opus 5.6 (Anthropic) developed the original arguments, text and programs and wrote the Lean files. OpenAI Codex subsequently developed the parity argument in the proof of Lemma~\ref{rank}, which removed a condition on the support of $\mu$ from an earlier version of the lemma, and identified the earlier identities in \cite{mnk,mnl}. Claude Fable 5.2 (Anthropic) added Corollary~\ref{generic} and Propositions~\ref{bennequin}, \ref{gridgenus} and~\ref{gridwrithe}. The inequality, the Fourier formula and the form of the limit law in Proposition~\ref{gridwrithe}, the proof of the variance formula by hand and the law of the linking number of a grid link were first found in a separate Claude session. No specialist has read the proofs.

For petal diagrams the convergence in law and of all moments of $v(K_{2n+1})/n^m$ in Theorem~\ref{main}(a), for one invariant $v$, and Proposition~\ref{polynomial} are also proved in Lean~4. Knots and invariants of finite type are not defined there. The invariant is any family of real functions of the crossing choices in the star-shaped diagrams, the closed plane polygons with $2n+1$ straight strands that join the tips of the petals. Three facts from knot theory are hypotheses on this family. They are known for $v$, but this is not proved in Lean. The alternating sum of $v$ over the changes of $m+1$ crossings of a star-shaped diagram is zero. The top strand of a petal diagram can be moved to the bottom. Two consecutive strands with neighbouring heights can be removed. The proof is a variant of the one given here. It cuts the knot into blocks and uses the central limit theorem for independent random vectors in place of Proposition~\ref{limit}. Joint convergence, the formula \eqref{limitformula} for the limit, part (c), the corollaries, the bounds for the genus and all results on other models are proved only on paper. The programs and the Lean files are archived at \cite{archive}.

\begingroup
\small\linespread{1}\selectfont

\endgroup
\end{document}